\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Antibandwidth and one-sided isoperimetry on products of paths},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}

\newcommand{\1}{\mathbf 1}

\newcommand{\boxp}{\mathbin{\square}}

\newcommand{\ab}{\operatorname{ab}}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Antibandwidth and one-sided isoperimetry\\on products of paths\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 3 January 2027
\end{center}

\begin{abstract}
We give an explicit formula for the antibandwidth of every Cartesian product of paths, answering a question of Billera and Blanco. The formula uses central coefficients of products of strings of ones. For arbitrary side orders we also determine the minimum open neighborhood of a prescribed number of vertices on one parity class. The two orders attaining this minimum can exchange roles as the size varies. A height function forces a labeling of large separation to face the intervening sizes on a single nested family. We bound the cost of changing ends by pairing opposite slices and closing an even path into a cycle. On the resulting grid with one order halved it suffices to control the ordinary vertex boundary at selected ranks. This last step includes finite integer comparisons for two short even orders.
\end{abstract}
\section{Exact formulas}

Write $P_n$ for the path on $0,\ldots,n-1$, and $G(n_1,\ldots,n_d)$ for the Cartesian product of these paths. Its vertices are adjacent when they differ by one in one coordinate and agree elsewhere. The antibandwidth of a graph $G$ with at least one edge is
\[
 \ab(G)=\max_{f}\min_{xy\in E(G)} |f(x)-f(y)|,
\]
where $f$ runs through the bijections from $V(G)$ to $\{1,\ldots,|V(G)|\}$.
In the final paragraph of Section~4 of \cite{BB}, Billera and Blanco asked for an explicit formula, singling out powers of paths of more than one edge. Their subscript counts edges, so their $P_\ell^d$ is our $P_{\ell+1}^{\Box d}$. Theorem~\ref{th:all} allows all side orders to vary independently.

The formulas for two-dimensional meshes and hypercubes are due to earlier work \cite{Ras,Wang}. Török and Vrt'o obtained the upper bound $n^3/2-3n^2/8+O(1)$ on cubic grids \cite[Theorem~3.1]{TV3} and bounds agreeing through the first two orders in general dimension \cite{TVd}. Our formula gives, for example,
\begin{equation}\label{eq:cubic}
 \ab(P_n^{\Box 3})=\frac{4n^3-3n^2-4n+\eta_n}{8},\qquad
 \eta_n=\begin{cases}
 3& n\text{ odd},\\
 8& n\equiv0\pmod4,\\
 4& n\equiv2\pmod4 .
 \end{cases}
\end{equation}
For $n=3,4,5,6$ the values are $9,25,51,92$.

For a polynomial $F$ we write $F[j]$ for its coefficient at $z^j$ and $F[<q]$ for the sum of coefficients of degree strictly below $q$. Coefficients outside the support are zero. Put
\[
 [r]_z=1+z+\cdots+z^{r-1},\qquad
 \ell(F)=\lfloor\deg(F)/2\rfloor,\quad
 u(F)=\lceil\deg(F)/2\rceil,\quad
 c(F)=F[\ell(F)].
\]
We set $[0]_z=0$ and omit the subscript $z$ when there is no ambiguity. We use $\Box$ for the Cartesian product and count vertices in a side order. All side orders are at least two. A factor of order one can be dropped. The one-dimensional value is $\lfloor n/2\rfloor$, as is seen by alternating the lower and upper halves of the label set and considering a vertex with a middle label.

\begin{theorem}\label{th:all}
For $2\le n_1\le\cdots\le n_d$, $d\ge2$, put
\[
 N=\left\lfloor\frac{\prod_i n_i}{2}\right\rfloor,\quad
 P=[n_1-2]\prod_{j>1}[n_j],\qquad
 C=\sum_{i=2}^d c\left([n_i-1]\prod_{j>i}[n_j]\right).
\]
Then
\begin{equation}\label{eq:main}
 \ab(G(n_1,\ldots,n_d))=N-C-
 \begin{cases}
 0,&n_1=2,\\
 (c(P)-1)/2,&\text{all orders odd},\\
 \min\{A[\ell(A)],A[\ell(A)+1]\},&\text{otherwise},
 \end{cases}
\end{equation}
where in the last case $A=P/(1+z)$. The division replaces a factor $[2b]$ by $[b]_{z^2}$.
\end{theorem}

For example, on the box with orders $3,5,6,9$ the ordinary suffixes give $C=30$. The two entries of $A$ are $15$ and $14$, giving antibandwidth $405-30-14=361$. The formula needs no search through labelings or subsets.

\begin{theorem}\label{th:three}
For $2\le a\le b\le c$, let $t=\max(0,a+b-c-2)$. Then
\begin{equation}\label{eq:three}
 \ab(G(a,b,c))=\left\lfloor\frac{abc}{2}\right\rfloor-
 \left\lfloor\frac{ab-\lfloor t^2/4\rfloor}{2}\right\rfloor .
\end{equation}
\end{theorem}

For example, in the $6$ by $7$ by $8$ grid the two terms are $168$ and $20$. Thus a minimum difference of $148$ is attainable and $149$ is impossible. Once $c\ge a+b-3$ the subtracted term stays at $\lfloor ab/2\rfloor$.

\begin{theorem}\label{th:power}
Let $d=m+1\ge2$. Set
\[
 X_j=[n]^j,\qquad G_j=[n-1]X_{j-1},\qquad
 g_j=c(G_j),\qquad C_m=\sum_{j=1}^m g_j.
\]
Then
\begin{equation}\label{eq:power}
 \ab(P_n^{\Box d})=\lfloor n^d/2\rfloor-C_m-
 \begin{cases}
 \big(c([n-2]X_m)-1\big)/2 & n\text{ odd},\\
 A[\ell(A)+1],\quad A=[n/2-1]_{z^2}X_m & n\ge4\text{ even},\\
 0&n=2 .
 \end{cases}
\end{equation}
\end{theorem}

\begin{theorem}\label{th:odd}
Let $3\le n_1\le\cdots\le n_d$ all be odd, $d\ge2$, and put
\[
 P=[n_1-2]\prod_{j>1}[n_j],\qquad
 F_i=[n_i-1]\prod_{j>i}[n_j]\quad (2\le i\le d).
\]
For $N=(\prod_i n_i-1)/2$ one has
\[
 \ab(G(n_1,\ldots,n_d))=N-H,\qquad
 H=\frac{c(P)-1}{2}+\sum_{i=2}^d c(F_i).
\]
The hunter number of this box is $H+1$.
\end{theorem}

For \eqref{eq:cubic}, $C_2=n$. If $n=2b+1$, inclusion-exclusion gives
\[
 c([2b-1][2b+1]^2)
 =\binom{3b+1}{2}-\binom{b+2}{2}-2\binom b2=3b^2+b-1 .
\]
For $n=2b\ge4$ the coefficient of $A$ in \eqref{eq:power} is
$\sum_{j=0}^{b-2}(2b-|2j-b+1|)$ by the triangular coefficients of $[2b]^2$. This is $(3b^2-2b-2)/2$ for even $b$ and $(3b^2-2b-1)/2$ for odd $b$. The case $n=2$ also gives \eqref{eq:cubic}.

\subsection{The obstruction to a single-size argument}

A vertex is even or odd according to its coordinate sum. List each parity in increasing weight (coordinate sum), with the larger coordinate first at the first difference on a tie. We call this the Hales order on that parity. A suitable choice of which parity goes first, reading both lists backwards, attains our bounds.

\begin{theorem}\label{th:profile}
Let the side orders be arbitrary, in nondecreasing order. Denote by $p_i(s)$ the number of neighbors of the first $s$ sites of color $i$ in the Hales order. For $s$ sites of specified color $e$ the minimum number of neighbors is
\[
 \begin{cases}
   p_e(s)&\text{if every order is odd},\\
   \min\{p_0(s),p_1(s)\}&\text{if some order is even}.
 \end{cases}
\]
\end{theorem}

In particular the second minimum can be evaluated from just two ranks using Lemma~\ref{lem:rank}. For an order two one can instead project away that coordinate and use the closed neighborhood in the remaining box, as explained in Section~\ref{sec:ends}.

The bipartite vertex boundary has a longer history. Raspaud et al.\ \cite[Section~3.1]{Ras} credit Bezrukov and Piotrowski with a mesh result. In the displayed case $n\equiv1\pmod4$ of the three-dimensional upper bound, Török and Vrt'o \cite[Eq.~(11)]{TV3} likewise credit them with the simplicial-order inequality on the even class. We refer to those accounts for these attributions. We prove the profile directly, including unequal even orders. The additional requirement for antibandwidth is to control \emph{one nested family} when different ends give the minimum at different sizes.

For example, consider $P_4^{\Box4}$. Each parity has size $128$. The two Hales orders give maximum excess neighborhood size $26$, so the construction gives separation $102$. At every fixed size one can choose an end of the box giving excess at most $25$, as can be checked from \eqref{eq:parrank}--\eqref{eq:parh}. Even the exact minimum neighborhood size at \emph{every} size, used separately, leaves room for separation $103$.

The box with orders $4,5,6,7$ illustrates the loss even with all orders distinct. Each parity has $420$ sites. In either order the maximum excess is $54$, but choosing the better corner separately at every size gives a maximum of only $53$. Could a labeling of separation $367$ exploit that freedom? It would give nested sets of all sizes from $171$ through $189$, with excess at most $53$, by Corollary~\ref{cor:chain}. By Lemma~\ref{lem:slices} it would suffice to record the four sizes on the $5$ by $6$ by $7$ slices. At size $171$ there are twelve feasible vectors. Keep at the next step only those feasible vectors obtained by increasing one component by one. The counts are
\[
 12,10,7,6,4,3,2,2,1,1,1,1,1,1,2,1,1,1,0.
\]
Thus $367$ fails, whereas the two reversed Hales lists give $366$. These direct counts are reproduced by \texttt{mixed\_example} in \texttt{verify.py}. The proof below avoids enumerating the vectors in general.

We first prove a neighborhood theorem under coordinatewise closure. We then orient edges by their labels. On a grid, a large separation forces this orientation to come from a height function. A run of sizes can consequently be tested on one nested family. For odd side orders one size suffices. In the even case we follow the family between two sizes where opposite ends of the box are forced. A change of end allows us to close a path into a cycle, or else requires more new vertices than the run allows. Section~\ref{sec:interval} gives the common estimate. We handle a side of order four first, then an even shortest side, then an odd shortest side with an even order present. The finite part of the latter argument is in Section~\ref{sec:short}. Section~\ref{sec:triples} treats unrestricted triples. The simultaneous rearrangement for unequal even rectangles, needed in the one-sided theorem, is proved in Sections~\ref{sec:slots}--\ref{sec:interp}.

Version 3 extends the formula to unequal orders in all dimensions. It also corrects the odd-run case of the cut comparison in Section~12 of version 2. For $t<Q$ an estimate there omitted the change of the left endpoint of a cumulative count. We retain both tails in \eqref{eq:tailcut} and use both endpoint deductions in \eqref{eq:runbound}. The one-sided formula and the results on triples and powers are unchanged.

\section{Neighborhoods within a parity class}\label{sec:rooted}

Write $M_i=n_i-1$ and $\Gamma(S)$ for the open neighborhood of a set $S$ on one parity. A set is \emph{rooted} if it contains $x-2e_i$ whenever it contains $x$ with $x_i\ge2$. Here $e_i$ is a coordinate vector. Write $I_\epsilon(s)$ for the Hales prefix of size $s$ on parity $\epsilon\in\{0,1\}$, and $p_\epsilon(s)=|\Gamma(I_\epsilon(s))|$. A reflected prefix need not be rooted.

\begin{lemma}\label{lem:shadow}
For any path orders, $\Gamma(I_\epsilon(s))$ is an initial segment on the other parity. A new vertex $x$ in the order contributes one new upper neighbor for each $i$ with $x_i<M_i$ and $x_j=0$ for all $j>i$. There is one further new neighbor at the first odd vertex.
\end{lemma}

\begin{proof}
The first predecessor of a nonzero vertex in the preceding layer is obtained by decreasing its last positive coordinate. This operation preserves weak order within a layer. Indeed, at the first difference it can erase the lead of the earlier vertex only if that vertex has zero suffix and the later one has just one unit there, in which case the images coincide. Thus the upper shadow is initial and has the stated increments. For a final layer of weight $w\ge2$, all layers of the other parity through $w-1$ are already covered by layers through $w-2$. The origin first appears when $w=1$.
\end{proof}

\begin{proposition}\label{prop:root}
In a box with arbitrary side orders in nondecreasing order, the Hales prefix minimizes the open neighborhood among rooted sets of either specified parity and size. In the odd box the assertion holds for arbitrary sets on that parity.
\end{proposition}

\begin{proof}
In one dimension a nonempty rooted set is already a prefix. In a path of order $2a+1$, the even and odd prefix neighborhood sizes for $s>0$ are $\min(s,a)$ and $s+1$. They are optimal without the restriction, by decomposing the selected sites into runs at spacing two. Each proper even run has at least as many neighbors as sites, and each odd run has one extra.

We give the two-dimensional argument first. The neighborhood of a rooted set is rooted. To check a decrease by two along the edge direction, the only case not obtained by moving both endpoints is the edge from coordinate one to two. The same selected endpoint also sees coordinate zero. Consequently the opposite vertices outside the neighborhood form a set closed under increases by two.

\smallskip
\noindent\textit{Two odd sides.}
Write the side orders as $2a+1,2b+1$ with $a\le b$. We may compress any set in a row or column to a prefix. In each parallel line the new neighborhood is a union of prefixes whose sizes are at most the old individual sizes, by the path result. Its size is their maximum. Repeating the operation terminates since a change decreases the sum of weights. In particular, we may assume rootedness.

Let $S$ be an even rooted set of size $s$ and $T$ the remaining odd vertices outside $\Gamma(S)$, of size $t$. There are $N$ odd and $N+1$ even vertices. Write $h=N-s-t$. Assume $s,t>0$, the endpoint cases being immediate. We show that $h\ge0$ and
\begin{equation}\label{eq:corner}
 h\ge a \quad\text{or}\quad s\le h^2 \quad\text{or}\quad t\le h(h+1).
\end{equation}
Suppose $S$ misses $y=2b$. Write $s_i$ for its size on the row $x=i$, and $d_i$ for the size of the neighborhood on that row minus $s_i$. Then
\[
 \sum_i d_i=h,\qquad d_i\ge0,\qquad s_{i-1}\le s_i+d_i\quad(i\ge1).
\]
Indeed, an even row misses its far endpoint. On an odd row the within-row path bound gives $d_i\ge1$ whenever the row is occupied. The same bound holds if the row is empty but an adjacent row is occupied. If $S$ meets $x=2a$, all even rows are occupied, giving $h\ge a$. Interchanging the coordinates treats the case of meeting only $y=2b$.

If neither far side is met, $s_{2a}=0$. For $s_i>0$ every odd row up to $i$ has paid at least one unit, by closure in the first coordinate. Thus
\[
 s_i\le\sum_{j>i}d_j\le h-\lceil i/2\rceil .
\]
The sum of the positive upper bounds is $h^2$. If both far sides are met, $S$ contains $(0,2b)$ and $(2a,0)$. Closure of $T$ under increases by two now excludes $x=0$ and $y=0$ from $T$. Reflect $T$ in the center. The resulting odd rooted set misses both far sides and has neighborhood excess at most $h+1$, since its neighborhood avoids the reflected $S$. The charged rows are now the even rows. Row zero is charged, and a positive row $i$ has size at most $h+1-(\lfloor i/2\rfloor+1)$. This proves $h\ge0$ and $t\le h(h+1)$.

For the even prefix the excess increases only at $(2j,0)$, $0\le j<a$, each time by one. There are $j^2$ earlier even sites at such a step. Thus it is at most $a$, and at most $h$ when $s\le h^2$. For the odd prefix the first increment is two, and the other positive increments occur at $(2j+1,0)$, $1\le j<a$, after $j(j+1)$ sites. Its excess is at most $h+1$ if $t\le h(h+1)$. These assertions follow from Lemma~\ref{lem:shadow}. In the last alternative of \eqref{eq:corner}, reflect the odd prefix of size $t$ to a terminal segment. Its neighborhood uses at most $t+h+1$ terminal even sites, leaving room for the even prefix of size $s$. In every case the two sizes are realized by compatible initial and terminal segments. The same holds on shrinking the terminal segment. Reflection and taking the full available complement therefore give the result for both parities.

\smallskip
\noindent\textit{A rectangle with an even side.}
Let the orders be $p\le q$, at least one even. Set $M=pq/2$. For a rooted set $S$ on color $e$ let $T$ consist of the sites of the other color outside its neighborhood. Write $s=|S|$, $t=|T|$, $h=M-s-t$. Assume $s,t>0$. A matching gives $h\ge0$. Write $b_e(p)=\lfloor(p+e)/2\rfloor$, and let $e'$ be the color of $T$ after reflection in both axes. We claim that
\begin{equation}\label{eq:bothsides}
 h\ge b_e(p)\quad\text{or}\quad s\le h(h-e)
     \quad\text{or}\quad t\le h(h-e').
\end{equation}
If $S$ misses $y=q-1$, use the row counts $s_i,d_i$ above. The within-row bound gives $d_i\ge0$, and $d_i\ge1$ when $i+e$ is odd and that row or an adjacent row is occupied. Indeed a nonempty rooted row starting at $y=1$ has both outer neighbors when the far endpoint is missed. If $S$ meets $x=p-1$, every row of the parity of $p-1$ is occupied. This gives $h\ge b_e(p)$. Interchanging the axes if only the other far side is met gives $h\ge b_e(q)$.

If both far sides are missed, each positive row $i$ satisfies
\[
 s_i\le\sum_{j>i}d_j\le h-\lfloor(i+1+e)/2\rfloor .
\]
Summing positive parts gives $s\le h(h-e)$. If both far sides are met, $S$ contains the first permissible site of each such side. Thus $T$ misses $y=0$ and $x=0$. For instance a site of $T$ on $y=0$ forces the rightmost permissible site on that line, adjacent to the indicated site of $S$ on $x=p-1$. Apply the preceding small-set estimate to the reflection of $T$, whose neighborhood excess is at most $h$. This proves \eqref{eq:bothsides}.

By Lemma~\ref{lem:shadow} the prefix excess increases only at $(i,0)$ with $i<p-1$ and at the first odd vertex. Counting the increases gives an upper bound $b_e(p)$, including $p=2$. Before $(2j,0)$ there are $j^2$ earlier even sites. Before $(2j+1,0)$ there are $j(j+1)$ earlier odd sites. Thus the first two alternatives in \eqref{eq:bothsides} give prefix excess at most $h$. In the third alternative reflect the prefix of color $e'$ and size $t$ to a terminal segment. Its neighborhood is terminal and leaves room for the first $s$ sites of color $e$. This proves the two-dimensional assertion.

\smallskip
\noindent\textit{Reduction in dimension at least three.}
Minimize the neighborhood and then the sum of Hales ranks among the allowed sets. Replace the sections at fixed coordinate $i$ by the appropriate lower-dimensional prefixes. In a section the neighborhood is a union of the inner neighborhood and the sets in the two adjacent sections, where present. These are now nested. If rootedness was required, it is preserved, since the sections two apart were nested in the appropriate direction. By induction and the choice of minimizer, every section is already initial.

Suppose $x$ is the first missing point and $y$ the last selected point, with $x$ earlier than $y$. They agree in no coordinate. We show $x_d>y_d$. Write $X,Y$ for the sums of the middle coordinates of $x,y$ and $M=\sum_{2\le i<d}M_i\ge M_1$. Suppose $\delta=y_d-x_d>0$. If $\delta\le X$, move $\delta$ units from the middle of $x$ to its last coordinate. The result follows $x$ and precedes $y$ by weight or the first coordinate. Sharing the first coordinate with $x$ and the last with $y$ is a contradiction.

Otherwise move all $X$ units to the last coordinate, obtaining $x'=(x_1,0,\ldots,0,r)$ with $r=x_d+X$. Keep the first coordinate of $y$ and change its last to $r$. For its new middle sum take the largest integer $J\le\min(M,Y+\delta-X)$ of the parity of $Y+\delta-X$. If no truncation is needed, distribute the extra units by increasing middle coordinates. The resulting $y'$ precedes $y$ and follows $x'$ by weight or first coordinate. With truncation, $y'$ has lower weight than $y$, and its weight minus that of $x'$ is
\[
 y_1-x_1+J\ge -M_1+M-1\ge-1.
\]
It is even, and equality of weights implies $x_1-y_1=J>0$ since the first coordinates differ. Again $x'$ is missing and $y'$ selected in the same last section. This proves the assertion.

Replace $y$ by $x$. Rootedness, if required, is preserved. At most one neighbor is added by Lemma~\ref{lem:shadow}, since $x_d>0$ and all earlier points are present. The first odd point has last coordinate zero here. The neighbor $y+e_d$ exists, has first predecessor $y$ and has no remaining selected neighbor. The replacement therefore contradicts the minimal rank sum.
\end{proof}

\section{Ranks, heights and odd boxes}\label{sec:height}

\subsection{The rank identities}

In all boxes let $F_i$ and $P$ have the definitions in Theorem~\ref{th:odd}, with $n_1\ge3$. For a vertex $x$ put $q_i=\sum_{j=i}^d x_j$ and $w=q_1$. Let $s$ be its rank on its parity, starting at one. Write $E_w$ for the sum of coefficients of $P$ at indices below $w$ of the parity of $w$, and $O_w$ for the sum at the other indices below $w$.
\begin{lemma}\label{lem:rank}
With $\epsilon=w\bmod 2$,
\begin{equation}\label{eq:rank}
 s=1+E_w+\sum_{i=2}^d F_i[<q_i],\qquad
 p_\epsilon(s)=1+O_w+\sum_{i=2}^d F_i[<q_i+1].
\end{equation}
\end{lemma}

\begin{proof}
Let $Y_i=\prod_{j\ge i}[n_j]$. Before the current layer there are
$[z^{w-2}]Y_1/(1-z^2)$ vertices on the selected parity. Among the vertices of weight $w$ earlier than $x$, those first differing at $i<d$ contribute
\[
 Y_{i+1}[<q_{i+1}]-Y_{i+1}[<q_i-M_i].
\]
Add one for $x$. The analogous neighborhood count includes all opposite layers through $w-1$. On layer $w+1$ use the same differences with both cutoffs raised by one and add $\mathbf1_{\{x_d<M_d\}}$. Indeed the first $d-1$ coordinates must be lexicographically at least those of $x$, by the first-predecessor rule. Telescope using
\[
 Y_1-z^{M_1-1}(1+z)Y_2=P,\qquad
 Y_i-z^{M_i}Y_{i+1}=F_i\quad (2\le i<d).
\]
The final contribution in the second count is
$Y_d[<q_d+1]+\mathbf1_{\{x_d<M_d\}}=1+F_d[<q_d+1]$.
\end{proof}

For any box with $n_1\ge3$ and an even order, write $P=(1+z)A$. For even powers this agrees with Theorem~\ref{th:power}. Pairing adjacent coefficients in \eqref{eq:rank} gives
\begin{align}
 s&=1+A[<w-1]+\sum_{i=2}^d F_i[<q_i],\label{eq:parrank}\\
 p_\epsilon(s)-s&=A[w-1]+\sum_{i=2}^d F_i[q_i].\label{eq:parh}
\end{align}
The formulas include $w=0$. In a power $F_i=G_{d-i+1}$.

\subsection{Heights from the labels}

The following argument applies to grids of arbitrary side orders. A matching between the colors is perfect in a balanced grid. In an odd box it can cover the entire smaller class and all but any one prescribed vertex of the larger class. Indeed, a path visiting every site once is obtained inductively by traversing parallel copies in alternating directions. In the odd case delete the prescribed vertex from this path and match the remaining two even paths.

\begin{lemma}\label{lem:height}
Suppose a labeling $f$ of a grid with $v$ vertices has separation at least $k$, with $3k>v-1$. There are integer heights $g$, of opposite parity on the two classes, increasing by one along every edge oriented toward the larger label. Order the vertices by increasing $g$, then decreasing $f$.

Call the classes $V,U$. If the $s$-th vertex of $V$ from the beginning lies strictly lower than the $t$-th vertex of $U$ from the end, where $s+t=k$ and $s,t>0$, the indicated prefix and suffix have no edge between them.
\end{lemma}

\begin{proof}
On a square, three consecutive rises would give a label difference at least $3k$. Thus a circuit of any square has two rises and two falls. The signed counts integrate to a height. In fact one may interchange consecutive steps in different coordinates without changing their signed sum, and then cancel steps in opposite directions on the same axis. This proves path independence.

Suppose there is an edge between the indicated sets. The two boundary levels must be $r,r+1$. Write $x$ and $y$ for the labels of the two boundary vertices. The ordering within levels implies $y\ge x+k$. Delete the boundary vertex from each segment, obtaining sets $S,T$ of total size $k-2$.

Consider the $k-1$ positions strictly between $x$ and $x+k$. A vertex there in $V\setminus S$ has height at least $r+2$. All its neighbors are in $T$. In fact a neighbor at level $r+1$ has label less than $x$ and so follows the boundary vertex of $U$. Likewise every vertex there in $U\setminus T$ has height at most $r-1$ and all its neighbors lie in $S$. All these neighbors are outside the interval by separation. Each of the two omitted groups is a proper subset of its color, since the boundary vertex of that color lies outside the interval. Match each group to distinct neighbors by the path observation above. The target colors differ, and the targets are disjoint from the already counted positions inside the interval. This puts at least $k-1$ vertices in $S\cup T$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:chain}
If $s\le\lceil |V|/2\rceil$ and $t\le\lceil |U|/2\rceil$, the two sizes in Lemma~\ref{lem:height} can be realized by sets without a cross edge. For equal classes of size $N$, let $k=N-H+1$. If $1\le L\le R<k$ and $R-L<H$, then on one fixed class there are nested sets $S_s$ of all sizes $L\le s\le R$ with
\begin{equation}\label{eq:chain}
 |\Gamma(S_s)|-s\le H-1 .
\end{equation}
\end{corollary}

\begin{proof}
Choose a middle order statistic of the heights on each side. Their parities differ. Reverse both heights and labels if necessary so that the chosen middle height of $V$ is lower.

For the second assertion order a perfect matching by the height of the lower endpoint. Take the edge of index $R$ and call its lower class $V$ and its lower level $r$. At least $R$ vertices of $V$ lie at or below $r$. At most $R-1$ vertices of $U$ lie below $r$, since their matching edges start below $r$. For $L\le s\le R$ we have $N-(k-s)=H-1+s\ge R$. The lemma applies simultaneously to all these pairs. The first $s$ vertices of $V$ avoid the last $k-s$ vertices of $U$.
\end{proof}

For the lower bound take Hales lists $v_1,\ldots,v_{|V|}$ and $u_1,\ldots,u_{|U|}$ and assign labels in the order
\[
 v_{|V|},\ldots,v_1,\ u_{|U|},\ldots,u_1.
\]
An edge $v_i u_j$ has $j\le p_V(i)$, hence separation $|U|+i-j\ge |U|-\max_i(p_V(i)-i)$. Here $p_V$ denotes the corresponding prefix profile.

\subsection{The odd box}

\begin{proof}[Proof of Theorem~\ref{th:odd}]
Take $V$ even and $U$ odd, of sizes $N+1,N$. Set $D_i=\sum_{j\ge i} M_j/2$, $D=D_1$. For even $w$ the first term $O_w-E_w$ of the excess in \eqref{eq:rank} changes by $P[w+1]-P[w]$ in a step of two. Products of strings of ones are symmetric and unimodal, and $P$ is centered at $D-1$. Thus a maximum occurs at $w=2\lfloor D/2\rfloor$. Since $P(-1)=1$, symmetry gives the value $(c(P)-1)/2$ for either parity of $D$. Each $F_i$ peaks at $q_i=D_i$. These choices are compatible, since the coordinates are $M_i/2$ except that $x_1$ is decreased by one if $D$ is odd. The maximum excess is $H$ and the preceding construction gives separation at least $N-H$.

Let $s$ be the rank at those choices, $k=N-H+1$ and $t=k-s=N-p_0(s)+1$. Write $C=\sum_{i\ge2}c(F_i)$. The total even coefficient mass of $P$ is $(P(1)+1)/2$, and adding $\sum_{i\ge2}F_i(1)$ gives $N$ by telescoping. The contributions $F_i[<D_i]$ are half their total masses. Thus
\[
 (s,t)=
 \begin{cases}
 ((N+2)/2,\ N/2-H)&D\text{ even},\\
 ((N+2-c(P))/2,\ (N+1)/2-C)&D\text{ odd}.
 \end{cases}
\]
These are positive and satisfy the median conditions. To check the height condition let $\prod_{i<d}n_i=2a+1$. Take even sites in increasing order of last coordinate, in any order within each slice. For a partial slice with $u$ sites, count all odd sites through that slice and at most $u$ in the next. The odd count through the slice exceeds the even count strictly before it by $a$. Proposition~\ref{prop:root} gives $H\le a$, so $3k>2N$. Corollary~\ref{cor:chain} now contradicts the optimal neighborhood size at $s$ if separation $k$ were possible.

In the hunting game, each round the hunters shoot a prescribed set and an uncaught invisible rabbit moves along an edge. The hunter number is the least number of shots per round guaranteeing capture. For completeness the maximum odd-side excess is $H+1$. Indeed a set of $t$ odd vertices has at least $N+2-s$ neighbors, since otherwise $s$ even sites could avoid it. Conversely the last $r$ odd sites avoid the first $\max(0,N-r-H)$ even sites by nesting, bounding their excess by $H+1$. Both orders are nested and optimal, so the hunter formula follows from Bolkema and Groothuis \cite[Theorem~16 in the preprint]{BG}.
\end{proof}

\section{Simultaneous compression and the two ends}\label{sec:ends}

Assume $d\ge2$ and at least one side order is even. Choose a coordinate $x$ of \emph{smallest even} order $n=2b$, leaving the other coordinates in sorted order. In the case $b=1$ the map forgetting $x$ identifies either color with the remaining box. Its neighbors correspond exactly to the closed neighborhood there. Ordering the remaining vertices by the ordinary Hales order also orders the original color by its Hales order: consecutive weights can tie after $x$ is restored, and then the earlier weight has $x=1$. The grid isoperimetric theorem \cite{BL,M,OS} proves Theorem~\ref{th:profile} in this case. Take $b\ge2$ from now on.

On cutting perpendicular to $x$, let $p_i$ denote the Hales neighborhood profile on parity $i$ in the remaining box, called a slice. We have $p_0(s)\ge s-1$, $p_1(s)\ge s$ by the matching argument in Section~\ref{sec:height}. Both are at least $s$ if there is another even order. The following plane result will be proved independently in Sections~\ref{sec:slots}--\ref{sec:interp}.

\begin{proposition}\label{prop:rectangle}
In a rectangle with even orders $p<q$ there is a map $C$ on subsets of either color, preserving color, cardinality and inclusions, such that
\[
  \Gamma(C(S))\subseteq C(\Gamma(S)).
\]
Write $(x,y)$ for its coordinates, with $y$ along the longer side. Every change decreases the pair $(\sum y,\sum x)$ in lexicographic order. Each fixed set admits the moves $(x,y)\mapsto (x\pm1,y-1)$ whenever in range.
\end{proposition}

\begin{lemma}\label{lem:slices}
Any nested family on the even vertices can be replaced by a nested family of the same respective sizes, with no increase in the respective neighborhoods, in which each slice $x=j$ is a Hales prefix. If these slice sizes are $z_j$, $0\le j<n$, then the neighborhood size is
\begin{equation}\label{eq:row}
 \sum_{j=0}^{n-1}\max\{p_{j\bmod 2}(z_j),z_{j-1},z_{j+1}\},
 \qquad z_{-1}=z_n=0 .
\end{equation}
When all orders are even the replacement can be made so that for $|i-j|=1$,
\begin{equation}\label{eq:adj}
 z_j\le\max\{1,p_{i\bmod 2}(z_i)\}.
\end{equation}
\end{lemma}

\begin{proof}
In each plane on $x$ and another even coordinate $y$ use Proposition~\ref{prop:rectangle} if the orders differ. To see why simultaneous application on all parallel planes works, let $S$ be the old set in one plane, and $B$ the old neighborhood there, including contributions from other planes. Then $C(B)$ contains the new inner neighborhood by the proposition. It also contains all the new contributions from other planes by inclusion. This proves the size bound in each plane.

For equal orders compress each line $x+y=\mathrm{const}$ toward the end with smaller $y$. Do the same on the lines $x-y=\mathrm{const}$. These are the diagonal shifts used for a square in \cite[Section~3.1]{AFGP}. Consecutive lines have lengths differing by one. Their edges form an alternating path. A positive number $r$ of sites on the shorter line see at least $r+1$ sites on the longer, and $r$ sites on the longer see at least the smaller of $r$ and the shorter length. The chosen ends attain both bounds as initial segments. Contributions from other coordinates are prefixes of the same line, so the union bound again applies.

On each coordinate of odd order compress each parallel line to its parity prefix by the one-dimensional result of Proposition~\ref{prop:root}. After these line and plane operations stabilize, every slice at fixed $x$ is rooted. Indeed, for any other even coordinate we can decrease it by two by moving $x$ by one in an available direction, then moving it back, decreasing the other coordinate each time. Now replace each slice by its Hales prefix, using Proposition~\ref{prop:root}. All operations preserve inclusion, and the same union argument applies to this replacement.

Repeat to stability. The quantities to decrease lexicographically are total weight excluding $x$, total weight, and sum of Hales ranks with $x$ placed first, summed over the family. Every nontrivial operation decreases this triple. At stability the contributions to each slice are nested, proving \eqref{eq:row}. When all orders are even, each nonzero point in slice $j$ has a predecessor in slice $i$ in the remaining coordinates by the two diagonal moves. If slice $j$ contains its origin and another point, it contains a point of weight two, whose predecessor in $i$ also sees the origin. This proves \eqref{eq:adj}.
\end{proof}

\begin{lemma}\label{lem:sort}
Sorting the even-indexed and odd-indexed sizes separately in decreasing order from the left does not increase \eqref{eq:row} if $z_{n-1}\le p_0(z_0)$. Sorting from the right works if $z_0\le p_1(z_{n-1})$.
\end{lemma}

\begin{proof}
At an integer threshold $c\ge1$ let $P_i$ be the positions of parity $i$ where $z_j\ge c$, and $Q_i$ those where $p_i(z_j)\ge c$. The even positions counted at this threshold in \eqref{eq:row} form
\[
 Q_0\cup N_{\rm path}(P_1).
\]
Write $a=|Q_0|$, $r=|P_1|$. Its size is at least $\max(a,r)$. Under left sorting the odd-position union always attains its analogous bound. On the even positions an increase requires $0<r<b$, $a\le r$ and an old union of size $r$, since the new odd prefix sees only $r+1$ sites. In that case $P_1$ was the last $r$ odd positions. Indeed matching each odd index to its left neighbor already gives $r$ sites, so membership forces the next odd index whenever there is one. Also $Q_0$ was contained in those last $r$ even partners. Thus $z_{n-1}\ge c>p_0(z_0)$. Summing the threshold counts proves the first assertion, and reversal proves the second.
\end{proof}

At least one sort applies. Indeed failure of both requires $z_{n-1}\ge z_0$ and $z_0\ge z_{n-1}+1$. The result is rooted from the chosen end in all coordinates. Right sorting followed by reflection in $x$ changes parity. Thus Proposition~\ref{prop:root}, in the original sorted order of the coordinates, gives the lower bound in Theorem~\ref{th:profile}. Both candidates are realized by reflecting $x$ if needed. Together with the all-odd case of Proposition~\ref{prop:root}, this proves Theorem~\ref{th:profile}.

\subsection{Closing the first coordinate}

Write $\Delta_D(s)$ for the minimum size of the closed neighborhood minus $s$ in a grid $D$. We use the following reduction from \cite{Prev}, including its short proof to make clear why it applies to this family. Put
\[
 D=P_b\boxp \text{(remaining box)}.
\]
If $z_{n-1}\le p_0(z_0)$ and $z_0\le p_1(z_{n-1})$, replacing the first path by $C_{2b}$ adds no neighbor in \eqref{eq:row}. At size $s$ the excess is then at least $\Delta_D(s)$.

Indeed the two parity classes on a cycle of length $2b$ have $b$ elements each. A nonempty set of $r$ on one class sees at least $\min(b,r+1)$ sites on the other, by counting incident gaps in cyclic order. In the ladder $P_2\boxp P_b$, an initial segment of either parity in increasing $P_b$ coordinate sees exactly the corresponding initial segment of that size on the other parity. Replace each cycle fiber of the set by such a ladder prefix. The fiberwise union bound proves that the neighborhood has not grown. Projecting out the binary coordinate identifies each parity with $D$ and the opposite neighborhood with the closed neighborhood in $D$.

For use below, the grid isoperimetric theorem \cite{BL,M,OS} gives $\Delta_D$ from the Hales order on \emph{all} sites. Here is the rank rule \cite{Prev}. For a box of orders $l_i$ sorted increasingly, put
$B_i=[l_i-1]\prod_{j>i}[l_j]$. At an endpoint with suffix weights $q_i$,
\begin{equation}\label{eq:ordinary}
 s=1+\sum_i B_i[<q_i],\qquad
 \Delta(s)=\sum_i B_i[q_i].
\end{equation}
The first identity follows by counting earlier vertices in the layer by first difference, as in Lemma~\ref{lem:rank}, now with all earlier layers. For the second, a nonempty prefix sees all sites through its current layer and exactly its upper shadow in the next one. Subtracting the two first-difference counts gives the formula.

\section{Peak ranks and the cost of changing ends}\label{sec:interval}
We prove the remaining case of Theorem~\ref{th:all}. When $n_1=2$, projection onto the remaining box reduces the problem to its ordinary width, by the binary-factor theorem of \cite{Prev}. For a rectangle of orders $a\le b$ with $a\ge3$ and even volume, the subtracted quantity in \eqref{eq:main} is $\lfloor a/2\rfloor$. In fact $C=1$ and the two middle coefficients of $[a-2][b]/(1+z)$ count the two parities of a string of $a-2$ sites if $b$ is even. If $b$ is odd, $a$ is even and all $(a-2)/2$ translates of $[b]$ cover both indices. This gives the known rectangular formula \cite{Ras,Wang}. The triple case is proved in Section~\ref{sec:triples}, including evaluation of the two central coefficients there. From now through Section~\ref{sec:short} take $d\ge4$, $n_1\ge3$ and smallest even order $2b$. Let $X$ be the product left on deleting this order, $V=|X|/2$, and $N=2bV$.

\subsection{Centered notation}
We use the same symbol for a box and its weight polynomial. In computations with centered coefficients, $I_j$ is the string of $j$ ones centered at zero, and $I_j^{(2)}$ has spacing two. Multiplication means convolution. For a centered polynomial $U$, its mass is $|U|$ and $U(x)$ denotes its value at displacement $x$ from the center. Put $\epsilon_U=0$ or $1/2$ according to the fractional part of its center. For ordinary products let $c_U=c(U)=U(\epsilon_U)$. We use $o=2\epsilon_X$ and $D=I_bX$ for the halved box, with its side orders sorted.

For an ordered box $U$, its width polynomials are the $B_i$ of \eqref{eq:ordinary}. In increasing order of the side lengths let $C_U$ be the sum of their central values, $\iota_U$ the sum restricted to those centered at integers and $\sigma_U=C_U-\iota_U$. The sum $C_U$ is the ordinary width because the upper central indices in \eqref{eq:ordinary} are simultaneously feasible. In any other order the same sum bounds $C_U$ from above. Indeed the count for a prefix still gives an upper bound on its boundary, and the minimum profile in each size uses the sorted order. Write $E_U=C_U-c_U$ for nonempty $U$. For the empty product use $C_U=E_U=0$ and $c_U=1$.

The following bounds will also be used when $U$ is a slice. Resolving a symmetric unimodal string into a nonnegative sum of centered strings means using the successive differences of its values from the outside in. On one summand the coefficient after convolution is
\[
 (I_f I_r)(x)=\max\{0,\min(f,r,(f+r)/2-|x|)\}.
\]
Thus a product containing $I_f$ has value at least $(1-|x|/f)$ times its maximum at $|x|\le f/2$. This follows on each trapezoid by considering $r\le f$ and $r\ge f$. If $U=I_l Z$ with $Z$ nonempty and the order sorted, then
\begin{equation}\label{eq:strings}
 c_U\ge(3l/4)c_Z,\qquad
 c_U\le C_U\le4c_U/3,\qquad C_U-c_U\le5c_Z/6.
\end{equation}
For the first inequality sum over the $l$ central sites of $Z$. On the integer lattice the distances sum to at most $l^2/4$. On the half-integer lattice write the distance as $j+1/2$. The orders $f,r$ in each trapezoid then differ in parity. For $0\le j\le(f-1)/2$, its fractional loss is at most $j/(f-1)$. For $r\ge f+1$ it is at most $j/f$, and for $r\le f-1$ use $\max(0,j-(f-1-r)/2)\le jr/(f-1)$. The sum of the $j$ is at most $l(l-1)/4$, and $f\ge l$. For the others let $t$ be the smaller endpoint value in a central window of $l$ sites. Removing it gives a central window of $l-1$ sites. Hence $C_U=c_U-t+C_Z$ and $c_Z/2\le t\le c_Z$. Also $c_U+3t\ge4c_Z$: for $l\ge4$ use the first bound, and for $l=3$ use $c_U=2c_Z+t$ on the half-integer lattice of $Z$ or $c_U=c_Z+2t$, $t\ge2c_Z/3$ on the integer lattice. Induction from a single factor proves the bounds.

\subsection{Two ranks with opposite forced sorts}
Set $a=A[\ell(A)]$, $a'=A[\ell(A)+1]$ and let $P_*$ be the sorted box with its shortest side removed. The leading factor $A$ in centered notation is
\[
 A=
 \begin{cases}
 I_{b-1}^{(2)}X,&n_1=2b,\\
 I_{e-2} I_b^{(2)}Z,& n_1=e<2b,\quad X=I_e Z .
 \end{cases}
\]
Its lattice is that of $X$. Its maxima on the two parities are $a,a'$. In fact for $U$ symmetric unimodal the sum of its translates by a centered step-two string peaks at a nearest central index on each parity: on shifting by two subtract the leaving term from the entering term and compare their distances to zero. For $n_1=2b$ the whole sequence is unimodal, since the translates of the next string all start before any ends. Thus $a\ge a'$ in that case.

By \eqref{eq:parh} the two maximal excesses are $a+C_{P_*}$ and $a'+C_{P_*}$. The indices realizing them are $w-1=\ell(A),\ell(A)+1$, respectively, with each subsequent width index at a nearest center. The real centers of $w$ and $q_2$ differ by $(n_1-1)/2$ and successive suffix centers differ by $(n_i-1)/2$. Rounding as specified in each case below gives coordinates in range. Put
\[
 H=\min(a,a')+C_{P_*}.
\]
We have $H\le N/n_d$. Indeed $a+a'$ is a central coefficient of $P=(1+z)A$ in Theorem~\ref{th:all}. For that coefficient and each width term except the last, omit the longest factor to bound the coefficient by the remaining mass. The suffix bounds including the last contribution of one telescope to $|P_*|/n_d$. The same argument bounds the width sum for any sorted box by its volume divided by its longest order.

For later use, if $e=n_1<2b$ let $z=c_Z$. Then
\begin{equation}\label{eq:oddgap}
 |a-a'|\le z,\qquad C_{P_*}\ge c_{P_*}\ge2z,\qquad a<H.
\end{equation}
For $o=1$ the two entries coincide. Otherwise put $h=(e-3)/2$. On differencing consecutive $I_{e-2}$ windows and reflecting the removed terms, the difference is a sum of $Z(t+h+1)-Z(t+h)$ for distinct $t$ in the step-two string. The positive and negative parts each total at most $z$. For the next bound use the two central entries of $Z$ on its half lattice or the central entry and both neighbors on its integer lattice, where $Z(1)\ge2z/3$.

In particular Theorem~\ref{th:power} follows from \eqref{eq:main} once its upper bound is proved, since for even powers of order at least four we have $a\ge a'$. The smaller of the two peak excesses gives separation $N-H$ by the construction of Section~\ref{sec:height}. Assume there is a labeling of separation $k=N-H+1$ or more. In particular $3k>2N-1$. We choose one rank at each of the two peaks and write $[L,R]$ for the interval between them. We will have $1\le L\le R<k$ and $R-L<H$. Apply Corollary~\ref{cor:chain}, reflecting an even factor if necessary, then Lemma~\ref{lem:slices} to the resulting nested family. Write $z_i(s)$ for the slice sizes. They are nondecreasing in $s$.

At either endpoint one sort in Lemma~\ref{lem:sort} would give a rooted set with excess at least $H$ by Proposition~\ref{prop:root}, and is therefore impossible without an increase. The forbidden sorts differ. If $L=R$ this is already a contradiction. Mark both endpoints and any intermediate ranks with $\Delta_D(s)\ge H$. By the closing argument every mark satisfies one of
\begin{equation}\label{eq:sign}
 z_0>p_1(z_{2b-1}),\qquad z_{2b-1}>p_0(z_0).
\end{equation}
The signs are mutually exclusive by matching. Consecutive marks with opposite signs must occur. At the first let $w$ be the end size on parity $i$ and let $z_*$ denote the opposite end, with $z_*>p_i(w)$. At the next mark the same ends have sizes $w',z'_*$. Then
\[
 w'>p_{1-i}(z'_*)\ge p_{1-i}(z_*),\qquad
 w'-w\le\text{distance between the marks}.
\]
A switch at consecutive integers is impossible, since $p_0(s)\ge s-1$ and $p_1(s)\ge s$ give $w'-w\ge2$.

We use the following form of normalized matching.

\begin{lemma}\label{lem:match}
In a product of paths a fraction $\theta$ of a layer sees at least a fraction $\theta$ of the next layer in its upper shadow, whenever the next layer exists.
\end{lemma}
\begin{proof}
Couple uniform sites at consecutive weights by a step increasing one coordinate. Induct on the number of factors. If the final coordinate is $i$, its probabilities at weights $r,r+1$ are proportional to $x_{r-i},x_{r+1-i}$, respectively, where $x$ is the layer sequence on the other factors. This sequence is log-concave with interval support. Indeed convolution preserves this property, as follows by multiplying the Toeplitz matrices $(x_{v-u})_{u,v}$ and using the formula for minors of order two. Log-concavity with interval support is equivalent to nonnegative minors of order two for these matrices.

The distribution of the last coordinate at weight $r+1$ is stochastically larger by the nondecreasing likelihood ratio in $i$, including the possible loss of a left endpoint or addition of a right one. Shifting it down by one makes it stochastically smaller than the first: the weights now agree on their common interval, with a possible extra left endpoint and lost right endpoint. Using the same uniform quantile therefore changes the coordinate by zero or one. In the first case use induction on the remaining factors, and in the second keep them fixed, sampling their conditional uniform distribution. This gives the desired coupling, starting from the deterministic case of a single path.
\end{proof}

\subsection{Opposite pairs and the minimum jump}
At either mark pair slices $i$ and $2b-1-i$, $0\le i<b$. Write $K_i$ for their total size and $D_i$ for the number of neighbors in the two slices minus $K_i$. Matching inside the slice gives $D_i\ge-1$, and
\[
 D_i\ge K_{i\pm1}-K_i
\]
for either existing adjacent pair. Every suffix of the $D_i$ has nonnegative sum by matching inside the corresponding subpath of even order. Since $\sum D_i\le H-1$, summing the adjacent inequalities gives
\begin{equation}\label{eq:pairs}
 K_0-H\le K_i\le K_0+H-1,\qquad
 bK_0-(b-1)H\le s\le bK_0+(b-1)(H-1).
\end{equation}
For the lower bound on $K_i$ discard $D_0\ge-1$.

Let $M_X$ denote the center of the weight range of $X$. For an allowed displacement $u\ge0$ put
\[
 S_X(u)=\frac12\sum_{|v|\le u}X(v).
\]
Suppose at both marks that $V-S_X(u)<K_0\le V+S_X(u)$. Then
\begin{equation}\label{eq:jump}
 w'-w>X(u+1).
\end{equation}
The same holds with equality allowed in the lower cut if $u\ge M_X$ or the last occupied layer below is positive. To prove this, let $j$ be the weight of the last site in the parity prefix of size $z_*$. Write $Q_l$ for the number of sites at weights $l,l-2,\ldots$ and $T_l=Q_l+Q_{l-1}$, with zero counts at negative indices. The neighborhood of the prefix through layer $l$ is the opposite prefix through $l+1$. Thus $w\le Q_{j-1}$ and $w'>Q_{j-1}$. At $j=0$ use $w=0$ and the second assertion directly. Consequently $K_0\le T_j$ at the earlier mark and $K_0>T_{j-1}$ at the later one. At $j>0$ the first inequality is strict: $w=Q_{j-1}$ would require $z_*>Q_j$. It follows that $|j-M_X|\le u$.

Let $\theta$ be the fraction of level $j$ used by $z_*$. At level $j-1$ the fraction in $w$ is at most $\theta$, since its neighborhood fits inside the larger prefix and Lemma~\ref{lem:match} applies. The neighborhood of $z_*$ contains the opposite prefix through $j-1$ and at least a fraction $\theta$ of level $j+1$. For $j=1$ every nonempty prefix in that level sees the origin. Hence, with $v=j-M_X$,
\[
 w'-w>(1-\theta)X(v-1)+\theta X(v+1)\ge X(u+1).
\]
This also handles the end layers by zero extension.

Lemma~\ref{lem:match} gives one further test used throughout. At any ordinary rank in a weight layer of $D$, the excess $\Delta_D$ is at least the smaller of the sizes of this layer and the next. Indeed the ordinary prefix sees the entire current layer in its closed neighborhood as well as its upper shadow in the next. A fraction $\theta$ of the current layer therefore gives at least the convex combination with coefficients $1-\theta,\theta$.

\section{A side of order four}\label{sec:four}
Here $b=2$. Use ordinary indices for the slice. Put
\[
 \begin{gathered}
 m=\lfloor\deg(X)/2\rfloor,\qquad x_j=X[m-j],\qquad c=x_0,\\
 X=[e]Z,\qquad g=c([e-1]Z),\qquad C=C_X=g+C_Z.
 \end{gathered}
\]
Then $c\ge3e c_Z/4$, $g\ge(e-1)c/e$, and $C\le4c/3$. The bound on $g$ follows by omitting the smaller endpoint of the central window. For integral center, $x_j\ge(1-j/e)c$ up to $e/2$.

At the two parity peaks we write $L_0,R_0$ for the ranks corresponding to $a,a'$ and $\lambda,\mu$ for their minimum and maximum. At these two ranks alone the signs in \eqref{eq:sign} must be opposite, so we may use them as our marks. With the notation $w,z_*,w',z'_*$ put $K=w+z_*$ and $K'=w'+z'_*$. The internal neighborhood on the two middle slices projects onto a closed neighborhood in $X$. The end slices also see at least the sizes of the adjacent middle slices. Hence
\begin{equation}\label{eq:fourtest}
 \lambda-K+\Delta_X(\lambda-K)\le K+H-1,\qquad
 \mu\ge2K'-H.
\end{equation}
The second estimate uses the end neighborhoods of total size at least $K'-1$ and the two adjacent copies of the ends. The first estimate remains necessary with $K$ increased to any $K_0\le\lambda$, by monotonicity of the minimum closed neighborhood size.

We will use the prefix count $Q_j$ of Section~\ref{sec:interval}, putting $Q_j=0$ for $j<0$. If the smaller end $w$ finishes in layer $j$ of its parity prefix, then
\begin{equation}\label{eq:2step}
 w'-w>\min(X[j],X[j+2]).
\end{equation}
Indeed $w'>p_{1-i}(p_i(w))$. The two-step neighborhood fills the prefix through $j$ and by Lemma~\ref{lem:match} includes at least the original fraction of layer $j$ in layer $j+2$. This proves \eqref{eq:2step}. The parity $i$ of $w$ is the parity whose sort is forbidden at $\lambda$.

\subsection{No shorter side}
Suppose $e\ge4$. Here $A=X$, $H=x_{1-o}+C$. Use upper suffix centers at $L_0$ and lower ones at $R_0$. With $\sigma=\sigma_X$,
\[
 2L_0=4V+1-(1+o)c-C+\sigma,\qquad R_0=L_0+c-\sigma.
\]
These are compatible central choices since the real centers differ by at least $3/2$. The ranks are positive and at most $2V$, with $\mu-\lambda<H$: for $o=0$ we have $\sigma\ge g$, while for $o=1$ we have $\sigma\le C_Z\le4c/9$. Also $H\le N/n_d$, so the chain conditions hold.

Suppose first $o=0$ and $L_0<R_0$. Here $i\equiv m+1\pmod2$ and $\mu-\lambda\le c/4$. If $w\ge Q_{m-1}$, then $z_*>Q_m$ and $w'>Q_{m+1}$, so
\[
 K'>V+c/2+x_1,\qquad \mu>2V+c+x_1-C>2V.
\]
If $w\le Q_{m-3}$, then $w'<Q_{m-1}$ and $z_*<Q_{m-2}$. Thus $K\le K_0=V-c/2-x_1$. The rank $\lambda-K_0=V+x_1-(C-\sigma-1)/2$ ends in layer $m$ or $m+1$, since $C-\sigma\le C_Z\le4c/9$. Its ordinary excess is at least $x_2$ by normalized matching. This contradicts \eqref{eq:fourtest}, since
\[
 C+(C-\sigma)/2\le 14c/9\le x_1+x_2+c/2.
\]
Otherwise $w$ finishes in layer $m-1$ and \eqref{eq:2step} gives a jump greater than $x_1$.

For $o=0$ and $R_0<L_0$ we have $i\equiv m\pmod2$ and $\mu-\lambda\le c/3$. Now $w\ge Q_m$ forces $K'>V+c/2+x_1+x_2$ and again $\mu>2V$. If $w\le Q_{m-4}$, then $w'\le Q_{m-2}$ and $z_*<Q_{m-3}$. Thus $K\le V-c/2-x_1-x_2$. Even discarding the excess in \eqref{eq:fourtest} gives
\[
 \lambda\le 2V-c+C-x_1-2x_2-1<2V-c,
\]
contradicting $2R_0=4V+1+c-C-\sigma$. Otherwise $w$ finishes in layer $m-2$ or $m$, giving a jump greater than $x_2\ge c/2$.

\subsection{A half-integer slice center}
Keep $e\ge4$ and suppose $o=1$. Now $L_0<R_0$, $i\equiv m+1\pmod2$, and the permitted gap $c-\sigma$ can be close to $c$. The estimate \eqref{eq:2step} alone may be too small. The first block in a slice layer locates the difficult interval.

The inequality $w\ge Q_{m-1}$ forces $K'>V+c$ and $\mu>2V+c-C$, impossible since $2R_0=4V+1-C-\sigma$ and $C\le4c/3$. Write $r=m-e\ge0$, using $m\ge\lfloor3(e-1)/2\rfloor$. Put
\[
 \begin{aligned}
 \alpha&=Z[m]=Z[r+2], & u&=Z[m+1]=Z[r+1],\\
 \alpha'&=Z[m+2]=Z[r], & D_0&=\alpha-\alpha'=c-x_1 .
 \end{aligned}
\]
Thus $c=g+u$. If $w\le Q_{m-3}+Z[r]$, then
\[
 w'\le Q_{m-3}+Z[r]+c=Q_{m-1}+Z[m].
\]
The prefix through the first block at weight $m$, of size $Q_{m-2}+Z[r+1]$, has neighborhood size $Q_{m-1}+Z[r+2]$. Since $w'>p_{1-i}(z_*)$, this bounds $z_*$ from above by that prefix size. It follows that
\[
 K\le K_0=V-c-x_1+u+\alpha'=V-2g+\alpha-u.
\]
The rank $\lambda-K_0=V+g-\alpha-(C-\sigma-1)/2$ lies between $V-c$ and $V+c$, so its excess is at least $c-D_0$. Substitution in \eqref{eq:fourtest} gives a contradiction if
\[
 4g-c-D_0-\tfrac32 C+\tfrac12\sigma-2(\alpha-u)
 =\tfrac32(g-C_Z)-3\alpha+u+\alpha'+\tfrac12\sigma\ge0.
\]
For $e\ge5$ the $e-1$ central entries summed by $g$ include the two endpoints of height $\alpha$ and interior entries of total at least $2c_Z$. In the integer-centered case $e\ge6$ use the center and its two neighbors, each neighbor at least $3c_Z/4$. For $e=4$ one has $g=c_Z+2\alpha$ and $u\ge c_Z/2$. Both cases now follow from $C_Z\le4c_Z/3$.

It remains that $w$ finishes in layer $j=m-1$ after its first block. The blocks have suffix weights $r,\ldots,j$, of sizes $Z[r],\ldots,Z[j]$. Suppose the last block used is $q\ge r+1$ with $t$ sites selected. On layer $j+2$ the two-step upper shadow fills blocks $r+2,\ldots,q+1$: decrease the suffix of any target by two units, possible since its weight is at least two. It also occupies at least $t\min(1,Z[q+2]/Z[q])$ sites of block $q+2$ by normalized matching twice within the suffix. Thus the shadow exceeds the selected part of layer $j$ by at least
\begin{align*}
 &\min\{Z[q]+Z[q+1], Z[q+1]+Z[q+2]\}-Z[r]-Z[r+1]\\
 &\hspace{12mm}\ge Z[j+1]+Z[j+2]-Z[r]-Z[r+1]=D_0.
\end{align*}
The pair starting at $r+1$ reflects to that starting at $j+1$, so the inequality follows from unimodality of two-term sums. As the two-step neighborhood contains the entire layer $j$, we get $w'-w>x_1+D_0=c$, a contradiction.

\subsection{A side of order three before the four}
Suppose $e=3$. Write $C'=C_{P_*}$, $\sigma=\sigma_{P_*}$ and let $F$ be the first maximum in $C'$. Here $A=(1+z^2)Z$ in ordinary coordinates. Put $h_0=a+C'$, $h_1=a'+C'$. Moving the four to the front gives
\[
 h_0\le c+C,\qquad h_1\le x_{1-o}+C.
\]
Indeed the prefixes in that order are rooted, so the sorted prefixes of the same parity do at least as well at every size. The first polynomial in the changed order is $X$, of the same degree as $A$.

Use upper suffix centers at both ranks, except for the first suffix at $R_0$ when $o=1$, where we round down. Then
\[
 2L_0=4V+1-(1+o)a-C'+\sigma,\qquad R_0=L_0+a-oF.
\]
The first two real centers differ by one with matching fractional parts. We have $c/2\le a<F\le c$. Indeed, for $Z$ of least order at least four, $F=c$ and $c-a=c_Z$. If $Z=[3]W$, use
\[
 [3]^2-[2][4]=z^2,\qquad [2][4]-(1+z^2)[3]=z+z^3.
\]
The bound on $a$ follows by omitting a central site of a three-site window. Thus $H\le7c/3$. Both ranks are positive and at most $2V$ (for $o=0$ the integral terms include $F$), and their difference in absolute value is less than $F\le H$.

First let $o=0$. Here $L_0<R_0$ and $i\equiv m+1\pmod2$. With $Z_j=Z(j)$ in centered coordinates,
\[
 R_0-L_0=a=2Z_1\le x_1=Z_0+Z_1+Z_2,\qquad x_1\ge2c/3.
\]
We need
\begin{equation}\label{eq:fourthree}
 2x_1+2x_2+c\ge3C,
 \quad\text{or equivalently}\quad 3Z_1+4Z_2+2Z_3\ge3C_Z .
\end{equation}
If $Z$ has least order at least four, use $Z_1\ge3Z_0/4$ and $Z_2\ge Z_0/2$. Otherwise write $Z=[3]T$. For $T=[3]$ we have $3\cdot2+4\cdot1\ge3\cdot3$. In all other cases $T_2\ge T_0/3$. This follows at once for least order at least four. For $T=[3]U$ with $U$ nonempty we need $U_0-U_1\le3U_2+3U_3$. This holds by the same distance bounds for least order at least four. For $U=[3]B$ it follows from $U_0-U_1=B_1-B_2\le U_2$, including the empty product $B$. Now
\[
 3Z_1+4Z_2-4Z_0=-T_0-T_1+7T_2+4T_3\ge0,
\]
which proves \eqref{eq:fourthree}.

If $w\ge Q_{m-1}$ then $K'>V+c/2+x_1$ gives $\mu>2V+c+x_1-C>2V$. If $w\le Q_{m-3}$ then $w'\le Q_{m-1}$, $z_*<Q_{m-2}$ and $K\le K_0=V-c/2-x_1$. The rank
\[
 L_0-K_0=V+c/2+x_1+(1-h_0+\sigma)/2
\]
lies between $V$ and $V+c/2+x_1$, by $h_0\le c+C$ and $2x_1\ge C$. Its excess is at least $x_2$. This contradicts \eqref{eq:fourtest}, since
\[
 H+(h_0-\sigma)/2\le x_1+c/2+3C/2\le c+2x_1+x_2.
\]
Otherwise \eqref{eq:2step} gives a jump greater than $x_1\ge a$.

Finally let $o=1$. Here $R_0<L_0$ and $i\equiv m\pmod2$. Write $u,v,p,t$ for the entries of $Z$ at distances $1/2,3/2,5/2,7/2$. Thus
\[
 c=2u+v,\quad x_1=u+v+p,\quad x_2=v+p+t,\quad a=u+v.
\]
We claim $F-a\le x_2$ and $v+2p\ge u$. For least order at least four, $v\ge2u/3$ and $p\ge u/3$ by the half-integer estimate, and $F-a=u$. For $Z=[3]W$, write $W_j=W(j+1/2)$. We have $F-a=W_0+W_1\le v$ and $v+2p\ge u=2W_0+W_1$ since $W_1\ge W_0/2$. In particular $x_1+x_2\ge c$ and $x_1\ge2c/3$.

If $w\ge Q_m$ then $K'>V+c+x_1$, forcing $\mu>2V$. If $w\le Q_{m-4}$ then $w'\le Q_{m-2}$, $z_*<Q_{m-3}$ and $K\le V-c-x_1-x_2\le V-2c$. By \eqref{eq:fourtest} this gives $\lambda\le2V-5c/3-1$. But
\[
 2R_0=4V+1-C'+\sigma-2F\ge4V+1-10c/3
\]
since $\sigma\ge F$ and $C'-\sigma+2F\le h_0-a+F$. In the remaining interval $w$ ends on layer $m-2$ or $m$, and \eqref{eq:2step} gives a jump greater than $x_2\ge F-a$. This completes the case of four layers.

\section{An even shortest side of order at least six}\label{sec:evenlead}
Suppose $n_1=2b$, $b\ge3$. Put $X=I_e Z$, $Z=I_f T$, where $2b\le e\le f$ and $T$ is nonempty. Write
\[
 B=I_{b-1}X,\qquad G=I_{e-1}Z,\qquad F=I_{f-1}T,\qquad
 c=c_X,\quad z=c_Z,\quad g=c_G,\quad C=C_X .
\]
These are the first three width terms of $D=I_bX$. The sparse sum is $A=I_{b-1}^{(2)}X$ and $H=a'+C$. The distance bounds of Section~\ref{sec:interval} give $a,a'\ge(b-1)c/2$. In fact
\begin{equation}\label{eq:alt}
 0\le a-a'\le z.
\end{equation}
Only $o=0$ needs checking. For $1\le j\le b$ the successive drops
\[
 d_j=X(j-1)-X(j)=Z((e+1)/2-j)-Z((e-1)/2+j)
\]
are nonnegative and nondecreasing. Subtracting the two sparse sums gives $d_{b-1}-d_{b-2}+\cdots+(-1)^{b-2}d_1$, between zero and $d_{b-1}\le z$.

Use upper suffix centers, except that $G$ at the second peak is rounded down if $o=0$. With $\sigma=\sigma_X$ we get
\[
 2L=2bV+1-(1+o)a-C+\sigma,\qquad R=L+a-(1-o)g.
\]
These choices are feasible as all real center gaps are at least $5/2$. We have $0<R-L<H$ by $g<c$, \eqref{eq:alt} and $C\ge c>z$. For $o=1$ every intervening rank lies between $bV-H+C/2$ and $bV$, since $G$ has integral center. For $o=0$ use $\sigma\ge g$ to get
\[
 |s-bV|\le(a+C-\sigma)/2\quad (L\le s\le R).
\]
In both cases $1\le L<R\le N-H$ since $H\le N/n_d$.

\subsection{Locating the end pairs}
We show at each mark that $|K_0-V|\le S_X(b+o/2)$. By \eqref{eq:pairs} we have $|K_0-V|\le H-\delta$, where
\[
 2b\delta=
 \begin{cases}
  2a'-a+C+\sigma,&o=0,\\
  C,&o=1.
 \end{cases}
\]
For $o=0$, cancellation in the sparse sum gives the exact identity
\[
 H-S_X(b)=E_X+c/2-X(b)+
   \sum_{\substack{1\le j\le b-2\\ j\equiv b\pmod2}} d_j.
\]
For example, when $b=3$ the term $a'$ is $c+X(2)$ and the last sum is $d_1$. Each displayed drop is at most the one following it. Since $X(b)\ge c/2$, the right hand side is at most
\[
 E_X+\tfrac12(c-X(b-1))\le E_X+(b-1)c/(4b).
\]
This is at most $\delta$. Indeed $2b\delta\ge (b-1)c/2+2c-2z+E_X$ by \eqref{eq:alt} and $g\ge c-z$, while $(2b-1)E_X+2z\le2c$ by \eqref{eq:strings} and $c\ge3bz/2$.

For $o=1$ the sum $a'$ equals $\sum_{j=0}^{b-2} X(j+1/2)$. We have
\[
 X(b-1/2)+X(b+1/2)\ge c+z/2 .
\]
To check this move $b$ out to $\lfloor e/2\rfloor$ and reflect the first of the two windows. For even $e$ the windows together cover the central $e$ sites and one more site at distance $e/2$. For odd $e$ they cover those sites and have an extra central site. Thus the assertion follows from the distance bounds on $Z$. Since $\delta\ge3z/4$ and $E_X\le5z/6$, the desired localization follows.

For $b=3,o=1$ we need the sharper cut $S=S_X(5/2)$. Put
\[
 P_0=H-S=C-X(5/2)\le17z/6\le17c/27,
\]
using the bound $z$ for each single drop of $X$. If $K_0\ge V+S$ then \eqref{eq:pairs} gives $s\ge3V+H-3P_0>3V$. If $K_0\le V-S$, then $K_1,K_2\le V+P_0$. As $s\ge3V-H+C/2$ we obtain $K_2\ge V-2P_0+C/2\ge V-c$. Therefore $D_2\ge\Delta_X(K_2)\ge X(3/2)\ge c-z$ by projecting the two middle slices onto $X$ and using Lemma~\ref{lem:match}. Since $D_1\ge-1$,
\begin{align*}
 s&\le3K_0+2(H-1)-D_1-2D_2\\
  &\le3V-H+3P_0-2(c-z)<3V-H+C/2,
\end{align*}
where the last step uses $z\le2c/9$. This is again impossible.

It follows from \eqref{eq:jump} that the switch costs more than
\begin{equation}\label{eq:evenJ}
 J=
 \begin{cases}
 X(7/2), & b=3,\ o=1,\\
 X(b+1+o/2), & \text{otherwise}.
 \end{cases}
\end{equation}
In particular $J\ge(b-1)z/2$, since the window in $Z$ defining $J$ contains at least $b-1$ sites at distances at most $b$. Equality at the lower cut causes no difficulty: the center of $X$ is at least $3(2b-1)/2>b+o/2+1$.

\subsection{Intermediate ranks on three suffixes}
The allowed rank gap $J$ is of the order of a single layer of $X$. Varying just the first suffix in \eqref{eq:ordinary} can cost as much as $(b-1)c$. We vary two more suffixes to fill the gaps, paying for both displacements out of the difference between a dense sum and a sparse one.

Write $u,v,w_0$ for the displacements of the first three indices in \eqref{eq:ordinary} from the real centers of $B,G,F$. Later indices are at their upper centers. Set $\eta=2\epsilon_F$. Take the following lists of $(u,v)$, reading each row from left to right and increasing $v$ by one within each interval.
\[
\begin{array}{ccl}
 b & o & (u,\,\text{range of }v)\\[2pt]
 \text{odd}&0&(1/2,\,[-(b-2)/2,(b-2)/2])\\
 \text{odd}&1&(0,\,[-(b-1)/2,(b-1)/2])\\
 \text{even}&0&(0,\,[1/2,(b-1)/2]),\quad(1,\,[-(b-3)/2,-1/2])\\
 \text{even}&1&(-1/2,\,[0,(b-2)/2]),\quad(1/2,\,[-(b-2)/2,0]).
\end{array}
\]
For each pair use all $w_0$ in increasing order with
\[
 |w_0|\le b-\eta/2,\qquad |v-w_0|\le(e-1)/2.
\]
Omit $w_0=-b$ if $f=2b$. For $b=3,o=1$ replace the first bound by $1+\eta/2$ when $v\ne0$ and $2+\eta/2$ when $v=0$. The choices are feasible: $|u-v|\le(b-1)/2$, and the third coordinate is $(f-1)/2+w_0-\epsilon_4$ where $\epsilon_4$ is the fractional part of the fourth width center. In particular if $f=2b$ then $\epsilon_4=(1-\eta)/2$, explaining the omitted value.

To mark every rank in the lists we need
\begin{equation}\label{eq:pay}
 B(u)-a'\ \ge\ g-G(v)+c_F-F(w_0).
\end{equation}
For $t>0$ on the difference lattice put
\[
 D(t)=X(t-1/2)-X(t+1/2)=Z(e/2-t)-Z(e/2+t).
\]
A drop of $G$ at midpoint $s>0$ is at most $D(s+1/2)$ by unimodality of $Z$. The multiplicity of $D(t)$ in $B(u)-a'$ is the number of samples strictly inside $(-t,t)$ in the unit-spaced string of length $b-1$ centered at $u$, less the number in the step-two string of that length centered at $1-o/2$.

For $o=1$ the difference is $\min(t,b-1-t)$ at integers $1\le t\le b-2$ and zero elsewhere. This supplies the drops of $G$, leaving a copy of $D(b-2)$ when $b\ge4$. For $o=0$ take $t=j+1/2$, $0\le j\le b-2$. The sparse count is $j+1$ if $j\equiv b-1\pmod2$, and $j$ otherwise. The dense count is $\min(2j+1,b-1)$ except at $u=1,j=(b-2)/2$ where it is $b-2$. The difference is zero for larger $j$. Again all required drops of $G$ are covered, leaving $D(b-3/2)$, since for $b=4,u=1$ only $|v|=1/2$ occurs.

Except when $b=3,o=1$, the remaining drop has $b/2\le t\le e/2$. Resolve $T$ into centered strings $I_r$. On each summand $Z=I_f I_r$ has unit descent on $[\ell,h]=[|f-r|/2,(f+r)/2]$. Thus $D(t)$ is the length of its intersection with $[e/2-t,e/2+t]$. Since $h\ge e-\ell$, this length is at least $\min(b,2(b-\ell))$ if $\ell\le b$. The loss on $F=I_{f-1}I_r$ is at most
\[
 \max\{0,|w_0|-|f-1-r|/2\}.
\]
For $\ell\le b-1/2$ use $|f-1-r|/2\ge\ell-1/2$ to see that this is at most the drop. For $\ell\ge b$ the loss vanishes, since at $\ell=b$ one has $\eta=1$.

When $b=3,o=1$ the entire difference $B(0)-a'$ is $D(1)$. At $v=0$ the loss on $F$ is at most two. A positive loss forces $|f-1-r|/2\le1+\eta/2$ and hence $\ell\le3/2+\eta/2\le e/2-1$, giving $D(1)=2$. At $|v|=1$ the amount remaining after subtracting $g-G(1)$ is $Z(e/2)-Z(e/2+1)$. A positive loss on $F$ then requires $|f-1-r|/2=\eta/2$ and $\ell\le1/2+\eta/2$. The remaining difference is one and covers the loss. This proves \eqref{eq:pay}.

\subsection{Distances between the marks}
Write $M_j(U)$ for the sum of the $j$ largest entries of $U$, padding with zeros. We use
\begin{equation}\label{eq:major}
 M_h(F)\ge M_k(Z)\quad\text{if}\quad 1\le k\le h\le f-1,\quad h(f-1)\ge kf.
\end{equation}
It suffices by centered decomposition to take $T=I_r$. The comparison is then between the $r$ largest entries of $I_h I_{f-1}$ and $I_k I_f$. The first trapezoid has at least the peak and at least the mass of the second. For $p\le q$ the $i$th largest entry of $I_p I_q$ is
$\max(0,\min(p,\lfloor(p+q-i+1)/2\rfloor))$. Thus once the first falls below the second it never rises above it again, proving the partial sum comparison.

Consecutive ranks varying only $w_0$ differ by $F(w_0)\le z\le J$. Write $l_v,h_v$ for the extreme displacements in each such list. When $v$ increases by one at fixed $u$, the forward rank difference is
\[
 G(v)-\sum_{l_{v+1}\le x<h_v} F(x).
\]
First exclude $b=3,o=1$. Compare the window of length $e-1$ in $Z$ centered at $|v|$ with the window for $J$. Moving the left end drops $k=b+(1+o)/2-|v|$ sites, so $G(v)-J\le M_k(Z)$. The subtracted interval contains $k+1$ central entries of $F$. Indeed
\[
 2h_v\ge k+1,\qquad 2l_{v+1}\le1-k,\qquad h_v-l_{v+1}\ge k+1 .
\]
For the first two bounds the outer limits $\pm(b-\eta/2)$ suffice, even with the lower limit changed to $-b+1$. For the limits involving $e$ use $e\ge2b$ and $b-|v|\ge(5+o)/2$ from the lists. For the length, two outer limits give at least $2b-1$, two limits from $e$ give $e-2$, and one of each gives at least $2b-2-|v|\ge k+1$ if $b\ge4$. At $b=3,o=0$ the sole step has $v=-1/2$, $l_{v+1}\le-2$ and $h_v\ge2$. This proves the three bounds, allowing either choice of a tied entry. Now \eqref{eq:major} with $h=k+1\le f-1$ bounds the step by $J$.

For $b=3,o=1$ compare with $X(7/2)$. The window drops three sites for $v=0$ and two for $v=-1$. When $\eta=1$ the intervals $[-3/2,5/2)$ and $[-5/2,3/2)$ respectively contain the four and three largest entries, so \eqref{eq:major} applies. When $\eta=0$, $e$ is odd and at least seven. Write $j=|v|\in\{0,1\}$. The dropped entries are $Z(e/2-3+t)$ for $0\le t\le2-j$, while the gained entries include $Z(e/2+j+t)$ for the same $t$. Since $e\le f$,
\[
 Z(e/2-3+t)\le Z(t+1/2)=F(t)+T(f/2+t)
 \le F(t)+Z(e/2+j+t).
\]
Indeed $f/2+t$ belongs to the window for the last term. The intervals $[-1,2)$ and $[-2,1)$ supply at least $\sum_{t=0}^{2-j}F(t)$, as required.

Only even $b$ needs a change of $u$. Write $v_0$ for the last $v$ at the old $u$ and $v_1$ for the first at the new one. Before subtracting the $F$ interval, the step equals
\[
 B(u)-\sum_{v_1\le v<v_0}G(v)=(I_{e+b-2}Z)(u).
\]
Indeed the subtracted string has length $b-2$ and center $u$, and $I_{b-1}I_e-I_{b-2}I_{e-1}=I_{e+b-2}$. Comparing the window centered at $|u|=o/2$ with the one for $J$, the left end moves by $3b/2$ and the right end moves outward. Thus the excess over $J$ is at most $M_{3b/2}(Z)$. The extremes are $h_{v_0}=b-\eta/2$ and $l_{v_1}=-b+\eta/2$, subject to the one omission. The $F$ interval therefore supplies at least $M_{2b-1}(F)$, enough by \eqref{eq:major} since $(2b-1)(f-1)\ge(3b/2)f$ for $f\ge2b$, $b\ge4$.

Finally, for the two external gaps take $w_0=\eta/2$ in the first and last lists, so its contribution cancels with that at $L,R$. For even $b,o=1$ the initial displacement from $L$ is $a-B(-1/2)\le0$ and the last rank equals $R$. For even $b,o=0$ both forward gaps are $(a-B(0))/2\le0$. These comparisons follow by moving the samples of the sparse sum towards the center.

For odd $b$ put $k=(b-1)/2$. At $o=0$ the first gap is
\[
 a/2-\sum_{j=1}^k G(j-1/2),
\]
and the final gap is no larger. Here $a/2=\sum_{j=1}^k X(2j-1)$, while $G(j-1/2)\ge X(j)-z\ge X(2j-1)-z$. At $o=1$ the first and final gaps are
\[
 a-B(0)/2-\sum_{j=1}^k G(j),\qquad B(0)/2-\sum_{j=0}^{k-1}G(j).
\]
Now $a=\sum_{j=0}^{2k-1}X(j+1/2)$ and $B(0)/2$ is the first half of this sum. Using $G(j)\ge X(j+1/2)-z$ bounds both gaps by $kz$. In either parity $kz\le J$.

Every gap between successive sorted marks in $[L,R]$ is crossed by a forward step of this list starting at $L$ and ending at $R$, even if some steps go backwards or outside the interval. A switch would require a gap greater than $J$, completing the proof for an even shortest order.

\section{Loss along a tail of the box}\label{sec:tail}
When the shortest order is odd, the halved side may occur deep inside the sorted box. We need to compare two layers there with the whole sum of width terms for a different order. This section bounds the accumulated error from replacing these terms by a single central layer.

Let $Z$ be a sorted product of orders at least three, with four excluded. Starting at an integer $s\ge6$, remove the first order $f$ if $f\le s$ and replace $s$ by $s+f-1$. Repeat until the product is empty or its first order exceeds the current bound. Denote the remaining product by $W$. For $d\ge3$ put
\[
 U_d(Z)=c_Z-Z(\epsilon_Z+d),\qquad P_d=\lfloor(d+1)^2/2\rfloor.
\]

\begin{lemma}\label{lem:tail}
With $s$ the initial bound,
\[
 E_Z-E_W\le\max\left(1,\frac{s+6}{2P_d}\right)U_d(Z).
\]
If the first order satisfies $f\ge2d$ the bound $(s+6)U_d(Z)/(2d^2)$ also holds.
\end{lemma}
\begin{proof}
For $Z=I_fT$ with $T$ nonempty put
\[
 k=(f-1)/2+\epsilon_Z-\epsilon_T,\qquad
 L_Z=c_T-T(\epsilon_T+k),\qquad \lambda_Z=L_Z/k .
\]
We have $1\le k\le f/2$. Dropping the farthest site of the upper central window gives $c(I_{f-1}T)$, so $E_Z-E_T=L_Z$. A single factor has $E_Z=0$ and needs no such identity.

For each positive step midpoint $t$ let $D_Z(t)=Z(t-1/2)-Z(t+1/2)$. We first claim
\begin{equation}\label{eq:step}
 D_Z(t)\ge2\min(t,f-t)\lambda_Z\qquad(0<t<f).
\end{equation}
Indeed $D_Z(t)=T(f/2-t)-T(f/2+t)$. With $T=I_gR$, the analogous identity shows $D_T(v)\ge D_T(u)$ for $0<u\le v$ and $u+v\le g$, since then $|g/2-v|\le|g/2-u|$. In particular the drops up to $g/2$ are nondecreasing. Put $r=\min(t,f-t)$. By symmetry and monotonicity the difference defining $D_Z(t)$ is at least $T(f/2-r)-T(f/2+r)$. In this last difference pair the drops around $f/2$. Those strictly below $f/2$ form a final segment of the first $k$ drops of $T$, of average at least $\lambda_Z$. Their mates are at least as large since $g\ge f$. A middle drop, if present, is at least the same average. The $2r$ terms give \eqref{eq:step}.

For $f\ge5$ we prove
\begin{equation}\label{eq:lambdas}
 E_Z-E_W\le(s/2+3)\lambda_Z
\end{equation}
when $T$ is nonempty. If $R$ is nonempty, sum \eqref{eq:step} for $T$ over its first $k$ drops. Their midpoints are at most $(f-2)/2+\epsilon_Z\le(g-1)/2$, giving $\lambda_Z\ge(k+2\epsilon_T)\lambda_T$. If $f$ is removed, induction for the remaining tail now requires only
\[
 k+\frac{(s+f-1)/2+3}{k+2\epsilon_T}\le s/2+3.
\]
This is strongest at $s=\max(6,f)$. For $f=5$ use $k=2$ and $s=6$. For $f\ge6$ put $l=k+2\epsilon_T$. The required inequality is $f+5/2\le l(3+f/2-k)$. For odd $f=2k+1$ use $l\ge k\ge3$. For even $f$ we have $l=f/2\ge3$ and $k\le l$. When $T$ is a single factor, $k\le s/2$ suffices, and if $f$ is retained the difference vanishes.

For $f\ge d+1$ the first $d$ multipliers $2\min(t,f-t)$ in \eqref{eq:step} sum to at least $P_d$: take $f=d+1$ and sum at $t=j+1/2+\epsilon_Z$, $0\le j<d$. For $f\ge2d$ the sum is at least $d^2$. Together with \eqref{eq:lambdas} this proves both assertions in this range.

It remains to treat $f\le d$ with a nonempty $T$. Summing \eqref{eq:step} through $t<f$ gives a multiplier of $\lfloor f^2/2\rfloor$ or $\lceil f^2/2\rceil$, at least $4k$ even when $f=3$. Thus $L_Z\le U_d(Z)/4$. In the length-$f$ window for $U_d(Z)$, each summand $T(x)-T(x+d)$ is nonnegative since $d\ge f$. At least $m=\lceil f/2\rceil$ start at $x\ge\epsilon_T$, one at $\epsilon_T$ and the others within $k$ steps. Consequently
\[
 mU_d(T)\le U_d(Z)+(m-1)L_Z.
\]
Write $A(s)=\max(1,(s+6)/(2P_d))$. When $f$ is removed use the lemma inductively on $T$ with $s+f-1$. Since $A(s+f-1)/A(s)\le1+(f-1)/(2P_d)$, it suffices that
\[
 \frac14+\left(\frac14+\frac{3}{4m}\right)
           \left(1+\frac{f-1}{2P_d}\right)\le1.
\]
For $f=3$ use $m=2$ and $P_d\ge8$. For $5\le f\le d$ use $m\ge3$ and $P_d\ge f-1$. This completes the induction, including the empty and single-factor bases.
\end{proof}

\section{An odd shortest side with an even order present}\label{sec:oddlead}
Let $e=2r+1<2b$ be the smallest order, where $2b$ is the smallest even one. Write $X=I_e Z$, $Y=I_b X$, so $\epsilon_Z=\epsilon_X=o/2$ and $Y$ is the polynomial of $D$. We take $b\ge5$ in this section and treat $b=3,4$ in the next. Put
\[
 \rho=\begin{cases}
 1,&\epsilon_Y=0,\\
 3/2-o,&\epsilon_Y=1/2,
 \end{cases}
 \qquad y=Y(\rho).
\]
Apply the stopping rule of Section~\ref{sec:tail} to $Z$ with initial bound $s=6b-1$ for $e\le2b-3$ and $s=3b-1$ for $e=2b-1$. Denote the remaining product by $W$.

\subsection{Comparing central layers with the peak excess}
We prove
\begin{equation}\label{eq:central}
 y+E_W\ge H.
\end{equation}
Order the factors as $e,2b,Z$. The parity prefixes here are rooted, so the smaller of their two peak excesses bounds $H$ from above. Using the average of the first two central candidates gives
\[
 H\le\tfrac12 c(I_{e-2} I_{2b} Z)+c(I_{2b-1}Z)+C_Z .
\]
It suffices to show
\begin{equation}\label{eq:windows}
 2Y(\rho)-c(I_{e-2} I_{2b} Z)-2c(I_{2b-1}Z)-2c_Z
 \ \ge\ 2(E_Z-E_W).
\end{equation}
The left hand side equals $\sum_{j\ge0}a_jD_Z(j+1/2+o/2)$, where $a_j$ is the total weight on $|u|\le j+o/2$ of the following function:
\begin{align*}
 &2(I_b I_e)(u-\rho)-(I_{2b} I_{e-2})(u-(1-o)/2)\\
 &\hspace{18mm}{}-2I_{2b-1}(u-o/2)-2I_1(u-o/2).
\end{align*}
Indeed its total weight is zero, and resolving $Z$ into centered strings gives the expansion. We will use the bounds
\begin{equation}\label{eq:coeff}
\begin{array}{c|cccc}
 & a_0 & a_1 & a_j\ (1\le j\le b-2)&a_j\ (j\ge b-1)\\ \hline
 e\le2b-3&\ge1&\ge5&\ge3&\ge0\\
 e=2b-1&\ge-1&\ge1&\ge1&\ge0
\end{array}
 \qquad a_{b-2}\ge3.
\end{equation}

First see why they suffice. Set $d=b-1$. For $e\le2b-3$ the first drop is at most the second since $Z$ has first order at least three. Thus the sum is at least $3U_d(Z)$, enough by Lemma~\ref{lem:tail} since $6b+5\le3P_d$. For $e=2b-1$ the first $d$ drops are nondecreasing since the first order of $Z$ is at least $2b-1$. The coefficient $3$ on the last compensates for $-1$ on the first, giving at least $U_d(Z)$. This suffices by the stronger bound of Lemma~\ref{lem:tail} since $3b+5\le(b-1)^2$ for $b\ge6$. At $b=5,e=9$ the first four coefficients are $(-1,1,2,3)$ or $(0,2,4,4)$, giving at least $5U_4(Z)/4$ by the ordering of the drops, again enough.

\subsection{The coefficient comparison}
Here are the details of \eqref{eq:coeff}. Use
\[
 T(x)=(I_b I_e)(x)=\max(0,\min(b,e,(b+e)/2-|x|)).
\]
The first coefficient for $o=0$ is $2T(\rho)-e-2$ and for $o=1$ it is
$2(T(1/2+\rho)+T(1/2-\rho))-2e-2$. These give the bounds on $a_0$, with $a_0\ge4$ for $o=1,e\le2b-3$. At $u=1+o/2$ both terms $T(u\pm\rho)$ are at least $(e+1)/2$ since $2u+2\rho\le b-1$. The other trapezoid is bounded by $e-2$, so $a_1-a_0\ge2$. For $o=0,e\le2b-3$ the nearer term $T(1-\rho)$ is at least $(e+3)/2$, giving $a_1-a_0\ge4$.

For $1\le j\le b-2$ the increments $a_j-a_{j-1}$ can change sign only from positive to nonpositive. Indeed both long single-string terms stay constant. While $T(u+\rho)$ is on its plateau so is $T(u-\rho)$, and the increment is positive. Once the farther term starts descending, its decrease of two after multiplication dominates the two possible unit decreases of the other trapezoid. The nearer term is nonincreasing at these sites and starts descending no later than the farther term reaches zero, since $2\rho\le\min(e,b)$. When both vanish the increment is nonpositive. It remains to check the other endpoint and the tail.

Put $\tau(x)=\max(0,x)(\max(0,x)+1)/2$ and
\[
 m=(b-1+o)/2-\rho,\qquad n=(b-1+o)/2+\rho,\qquad
 P(l)=l(l-o)-2\tau(l-m)-2\tau(l-n)
\]
for integers $l\ge0$, with $P(l)=0$ for $l<0$. Summing the excluded tails of the trapezoids gives
\begin{align*}
 a_j&=P(r-j+b-1) &&(j\ge b-1),\\
 a_{b-2}&=P(r+1)+4-2o-\mathbf1_{\{e=3,\ o=0\}} .
\end{align*}
In detail, the first excluded positive site is $j+1+o/2$. On the two outer slopes the first trapezoid starts at heights $(l-m)_+,(l-n)_+$ for $l=r-j+b-1$, giving the two triangular sums. The second one starts at $(l-o)_+$ and $(l-1)_+$, of total tail sum $l(l-o)$ for $l\ge0$. The slope formulas apply from $j=b-2$ since $b-1+o/2-\rho\ge |b-e|/2$ and $b-1+o/2-(1-o)/2\ge b-(e-2)/2$ except for $e=3,o=0$. In that case one term of the second trapezoid has height one instead of two. The remaining sites of the long string give $4-2o$ at $j=b-2$.

The first differences of $P$ are nonnegative up to $m$, constant and nonnegative from there to $n$, and decreasing thereafter. For $o=0$ we have $m+n=b-1$ and
\[
 P(b-1)=2mn-b+1\ge2,\qquad P(b)=P(b-1)-3 .
\]
For $o=1$ we have $m+n=b$ and
\[
 P(b)=2mn-2b\ge2,\qquad P(b-1)=P(b)+2.
\]
These inequalities use $b\ge5$ and $n-m\le3$ for $o=0$, $n-m\le2$ for $o=1$. Thus $P$ is nonnegative through $b-1$. For $o=1$ it is at least two from $2$ through $b$, and for $o=0$ we also have $P(2)\ge2$. This proves \eqref{eq:coeff} and hence \eqref{eq:central}.

\subsection{A mark in each block}
We next use \eqref{eq:central}. The argument will also apply to some of the short orders in Section~\ref{sec:short}. Put $C=C_{P_*}$, $\iota=\iota_{P_*}$, $c=c_X$, $z=c_Z$. Write $w=c_W$ when $W$ is nonempty, and $w=0$ otherwise. We have $E_W\le w/3\le z/3$ by \eqref{eq:strings}. Also $y\ge2z$, since the window $I_b I_e$ for $Y(\rho)$ counts an upper central entry of $Z$ at least twice.

Use the two central indices of $A$ and round all remaining indices up in the sorted order. The first coordinates are $(e-1)/2-o$ and one more. Thus
\[
 2L=N+1-(1+o)a-\iota,\qquad R=L+a .
\]
By \eqref{eq:oddgap} and \eqref{eq:central},
\[
 a\le H+z-C\le y-2z/3.
\]
For $o=0$ we have $a+\iota\le H+z\le2y$. For $o=1$ we have $2a+\iota\le2H-C\le2y$, and $\iota\ge1$ since the last even factor of $P_*$ has an integrally centered width term. In particular $L\ge N/2-H$, $R\le N/2+H$ and $1\le L\le R\le N-H$, since $H\le N/n_d$. The gap is less than $H$.

Every rank of $[L,R]$ is in a weight layer of $D$ with displacement from its center in the following list:
\[
 \begin{array}{c|c}
 \epsilon_Y=0&-1,\ 0\\
 \epsilon_Y=1/2,\ o=0&-1/2,\ 1/2\\
 \epsilon_Y=1/2,\ o=1&-1/2.
 \end{array}
\]
Indeed $2L\ge N+1-2y$, $2R\le N+1+y$, and $R\le N/2$ for $o=1$. On the integer lattice $Y(0)\ge y$ and $Y(0)\equiv N\pmod2$, so the right rank is at most $(N+Y(0))/2$. On each listed layer the smaller of its size and that of the next is at least $y$. If $E_W=0$, Lemma~\ref{lem:match} marks every rank in the interval, and a switch is impossible.

Suppose $E_W>0$, so $W=I_f T$ has at least two factors. Group each listed layer of weight $q$ into blocks indexed by the coordinates preceding $W$ in the sorted box $D$. Write $p$ for the sum of the orders of these coordinates minus their number. Then $f\ge p+3$. Indeed the degree preceding the original $Z$ in the product $I_b I_e Z$ is $b+e-2$, and the initial stopping bound exceeds this by at least two. Each removed factor adds its degree to both. The first retained order exceeds $b$, so that after sorting all these factors still precede $W$.

Each prefix choice leaves a feasible weight $v$ in $W$, with
\[
 -p/2-1\le v-M_W\le p/2+1/2,\qquad M_W=\deg(W)/2.
\]
Choose a vertex in this block by rounding up all width centers in $T$. The coordinate at $f$ is $f/2+v-M_W-\epsilon_B$, where $B$ is the first width term of $T$. The displayed bounds and $f\ge p+3$ place it between zero and $f-1$.

Let $B_*$ be the sum of the width contributions preceding $W$ at the chosen vertex. We claim
\begin{equation}\label{eq:block}
 B_*+\min(W[v],W[v+1])\ge\min(Y[q],Y[q+1]).
\end{equation}
Write $U,U'$ for the counts in strictly earlier blocks at weights $q,q+1$. Counting at the first differing coordinate gives
\[
 B_*+W[v]=Y[q]+U'-U .
\]
Indeed at each prefix position the difference between the two earlier counts is the width term there minus the current layer size plus the remaining suffix layer size, and the latter terms telescope. All upper neighbors of the earlier blocks belong to earlier blocks in the next layer, because increasing any prefix coordinate moves a block earlier. By Lemma~\ref{lem:match} we have $U'/Y[q+1]\ge U/Y[q]$. Thus $U'-U\ge\min(0,Y[q+1]-Y[q])$. Including the chosen block in both counts proves the corresponding inequality with $W[v+1]$ on the left of the identity. Together these prove \eqref{eq:block}.

The first width term within $W$ at the chosen vertex equals
\[
 W[v]-T[v-f+1]=W[v+1]-T[v+1].
\]
The smaller subtracted entry is at most $c_W-c(I_{f-1}T)$, since the farther index has distance at least $(f-1)/2+\epsilon_W$ from the center of $T$. Adding $C_T$ therefore gives at least $\min(W[v],W[v+1])+E_W$. By \eqref{eq:block} the rank has ordinary excess at least $y+E_W\ge H$. The selected ranks have gaps at most $2w$, since consecutive blocks have at most $w$ sites each. Adjoining $L,R$ and restricting to $[L,R]$ preserves this bound, including a possible initial or final part of a block.

\subsection{The cost of the switch}
Put $k=\lfloor3b/2\rfloor$. We are in the case $E_W>0$. The product $X$ contains a factor of order $f\ge3b$. Summing $X(t)\ge(1-t/(3b))c$ up to $k-o/2$ gives
\[
 S_X(k-o/2)\ge
 \begin{cases}
 c(k+1/2-k(k+1)/(6b)), & o=0,\\
 c(k-k^2/(6b)), & o=1 .
 \end{cases}
\]
Both exceed $bc+w/3\ge H$, by $k\ge(3b-1)/2$, $w\le c$ and $b\ge5$. Thus \eqref{eq:pairs} and $|s-N/2|\le H$ allow \eqref{eq:jump} with $u=k-o/2$.

Finally $X(k+1-o/2)\ge2w$. Fix the factors of $Z$ before $W$ at a joint upper central weight. When $e\le2b-3$ use offsets $-1,0,1$ in $I_e$. The three $W$ displacements are between zero and $f/2$, with mean at most $k+1$. Since $f\ge6b$, their total mass is at least $3w(1-(k+1)/(6b))\ge2w$. When $e=2b-1$ use offsets $1,2,3,4$. The four displacements are between zero and $k\le f/2$, and each contributes at least $w/2$. This proves the claim. A switch therefore needs a gap strictly greater than $2w$, completing this case.

\section{The two short even orders}\label{sec:short}
Suppose that $2b$ is the first even order, $b=3$ or $4$, and that the smallest order $e$ is odd and less than $2b$. Write the box with one $2b$ removed as
\[
 X=I_e I_f I_g R,\qquad T=I_gR,\qquad Z=I_fT.
\]
Here $e\le f\le g$, and $R$ may be empty. As before $Y=I_bX$, $o=2\epsilon_X$, and $N=b|X|$. The leading factor $A$ is $I_{e-2}I_b^{(2)}Z$, with step two on the indicated factor. Write $a=A(o/2)$ and $a'=A(1-o/2)$. The two peaks of the rooted orders are $a+C_P$ and $a'+C_P$, for $P$ the sorted box with $e$ removed. Put $H=\min(a,a')+C_P$.

\subsection{Three small odd factors}
Consider $e=f=3$ and $g<2b-1$. We can use the block argument of Section~\ref{sec:oddlead} by starting the tail later. Set $s=b+g+4$, apply the stopping rule to $R$, and write $W$ for the remaining box. Put $y=Y(\rho)$ with the same choice of $\rho$ as in that section. We claim
\begin{equation}\label{eq:shortblocks}
 y+E_W\ge H.
\end{equation}
Order the original factors as $3,3,g,2b,R$. The rooted order in these coordinates gives
\[
 H\le a'+c(I_2 I_g I_{2b} R)+c(I_{g-1} I_{2b}R)
             +c(I_{2b-1}R)+c_R+E_R.
\]
This uses the peak bound in the parity giving $a'$, even if the factors in the displayed order are not increasing. It also holds for empty $R$, with $c_R=1$, $E_R=0$.

Subtract all terms on the right except $E_R$ from $y$. The result is a linear combination of the successive outward drops of $R$, starting at $\epsilon_R$. The coefficients are
\[
\begin{array}{cc|ll}
 b&g&o=0&o=1\\\hline
 3&3&(2,4,2)&(7,8,4,1)\\
 4&3&(2,8,7,3)&(11,16,12,5,1)\\
 4&5&(3,7,8,5,3)&(11,17,16,11,5,1).
\end{array}
\]
For example, the entry in column $o$ at index $j$ starting at zero is obtained by substituting $R=I_{2j+1+o}$. All further entries vanish, since all the windows then lie inside this string and their total lengths, with multiplicity, agree. This gives a lower bound $2U_3(R)$ in the first row and $2U_4(R)$ otherwise. The tail estimate applies since $s+6=16$ in the first row and $s+6\le19$ in the others. This proves \eqref{eq:shortblocks}.

The prefix preceding $R$ in the halved box has degree $b+g+2$ (equal factors can be interchanged). Thus if $W$ is nonempty its first order $h$ is at least the preceding degree plus three. The rank bounds and blocks of Section~\ref{sec:oddlead} apply without change. To verify the jump estimate when $E_W>0$, put $k=\lfloor3b/2\rfloor$ and $w=c_W$. We have $h\ge b+g+5$ and $c_X\ge2w$. Indeed one can put the intervening factors at an upper central weight and use the central terms of $I_3^2 I_g$. The bound for a product containing $I_h$ gives central half-mass through $k-o/2$ at least $c_X(k-k^2/(2h))$, strictly larger than $bc_X+w/3\ge H$. Here $k=4,h\ge11$ or $k=6,h\ge12$. At least four points of $I_3^2I_g$ have offset one. Fix the other intervening factors at an upper central weight. Each of these four points then contributes at least $w/2$ to $X(k+1-o/2)$, since the required $W$ displacement lies between $0$ and $k\le h/2$. Hence the mark gaps are at most the jump threshold.

\subsection{Ranks for the remaining boxes}
Assume now that $f\ge5$ or $f=3$ and $g\ge2b-1$. We give a finite certificate for the remaining coefficient comparisons. The number of factors and the side orders are unrestricted. The certificate selects three or four initial suffix indices. It works by linearity on short centered strings and on one constant function. We give all reductions, bounds and tests here. The file \texttt{verify\_marks.py} includes the lists of indices and checks the comparisons using integers.

Use the order $e,\min(f,2b),\max(f,2b),T$ to bound $H$. The first two ordinary width polynomials after $A$ are
\[
 (G,Q)=
 \begin{cases}
 (I_{2b-1} Z,I_{f-1}T),& f\ge2b,\\
 (I_{f-1} I_{2b} T,I_{2b-1}T),& f<2b.
 \end{cases}
\]
Write $G_0=c(G),Q_0=c(Q),t=c_T$, $q=2\epsilon_Q$. Then $2\epsilon_G=o$ and
\[
 H\le a'+G_0+Q_0+C_T\le H_*:=a'+G_0+Q_0+4t/3.
\]
We use the first bound on the right for the marks, the second for localization. The order giving this bound is sorted through $G$, but the factor of order $2b$ can precede smaller factors in $T$.

Use the actual sorted order to place the two peaks. Round all suffix centers up at both peaks, with one exception. At the second peak round the $G$ center down when $e\ge5$. Write $\eta=\mathbf1_{\{e\ge5\}}$ and put
\[
 l_0=-(1+o)a-(1-o)G_0,\qquad
 r_0=l_0+2a-2\eta o G_0.
\]
The first coordinate is $(e-1)/2-o$ at the first rank and $1+\eta o$ larger at the second. Both choices are feasible, including $e=3$. If $P'$ is the sorted box left after $G$, the two ranks, in the notation of Section~\ref{sec:oddlead}, satisfy
\[
 2L=N+1+l_0-\iota_{P'},\qquad 2R_*=N+1+r_0-\iota_{P'}.
\]
We will check $r_0\ge l_0$. Then $R_*-L\le a<H$, and the height conditions follow as before from $H\le N/n_{\max}$, $L\ge N/2-H$ and $R_*\le(N+1+a)/2$.

Measure an ordinary rank $s$ by $\xi(s)=2s-N-1+\iota_T$. We use bounds $l\le\xi(L)$, $\xi(R_*)\le r$ and $|2s-N-1|\le M$ throughout the interval. If $g\ge2b$, take
\[
 l=l_0-(1-q)Q_0,\quad r=r_0-(1-q)Q_0,\qquad
 M=\max(-l+4t/3,r).
\]
These follow by separating the first term of $P'$ and using $0\le\iota_T\le C_T$. For $g<2b$, use
\[
 l=l_0-Q_0-4t/3,\quad r=r_0+4t/3,\qquad M=\max(-l,r).
\]
Indeed $0\le\iota_{P'}\le C_{P'}\le Q_0+C_T$ by putting the order $2b$ first in $P'$ to bound its ordinary width.

Take $j=b+o/2-o\mathbf1_{\{e<7\}}$. Let $S$ be the sum of the coefficients of $X$ from the center through $j$, giving weight $1/2$ to the central coefficient on the integer lattice. We check
\begin{equation}\label{eq:smallprice}
 bS\ge(b-1)H_*+M/2.
\end{equation}
The opposite-pair estimate gives $V-S<K_0\le V+S$, where $V=|X|/2$. In the upper estimate one can drop an extra $1/(2b)$ since $V+S$ is an integer. At two marks with opposite signs the required increase is therefore strictly larger than $J=X(j+1)$.

Let $m\le h\le d'$ be $b,e,f$ in increasing order. These are the first three orders of the halved grid, followed by $T$. Write $B,V_2,F$ for the first three ordinary width polynomials and $W_4=I_{g-1}R$ for the fourth. For a centered polynomial define
\[
 \beta_U(x)=2\sum_{v<x}U(v)-\sum_v U(v).
\]
In each test we specify displacements $u,v,w,z$ for those four widths, leaving all later indices at their upper centers. Require
\[
 2|u-v|\le m-1,\quad 2|v-w|\le h-1,\quad
 2|w-z|\le d'-1,\quad 2|z-\epsilon_5|\le g-1.
\]
Here $\epsilon_5$ is the fractional part of the fifth width center, or $1/2$ for a missing fifth factor, since then the fourth index itself must be between $0$ and $g-1$. These tests, with the indicated lattices, are precisely feasibility of the first four coordinates. Beyond them feasibility follows from taking the upper centers. If $f\ge2b+3$, we use only $u,v,w$ and set $z=\epsilon_{W_4}$.

The test for a mark and its rank value are
\begin{align}
 B(u)+V_2(v)+F(w)+W_4(z)-c(W_4)&\ge a'+G_0+Q_0,\label{eq:smallmark}\\
 \xi&=\beta_B(u)+\beta_{V_2}(v)+\beta_F(w)
             +\beta_{W_4}(z)-\beta_{W_4}(\epsilon_{W_4}).\label{eq:smallxi}
\end{align}
Indeed the remaining contributions to the ordinary width, together with $c(W_4)$, sum to $C_T$. In \eqref{eq:smallxi}, taking every upper center in $T$ contributes $-\iota_T$ before shifting the rank. Check that in a list starting at $l$, continuing with these $\xi$ values, and ending at $r$, each forward difference is at most $2J$. The intermediate values need not all lie between the endpoints. Any gap inside the actual interval must be crossed by at least one forward step. This proves the required gap bound.

\subsection{Reduction to bounded strings}
All the comparisons just described are linear on a fixed lattice if both alternatives in the maximum for $M$ are checked. The peak $c$ of an ordinary product is a specified central coefficient. A balance at a bounded displacement also uses only central coefficients. For example,
$\beta_U(-x)=-\beta_U(x)-2U(x)$ and for $x>0$ the balance counts twice the positive sites strictly below $x$, with a central entry counted once if present.

For $f\ge2b+3$ decompose $T$ by successive differences into a sum of centered strings $I_r$. Each has the lattice of $T$, and $\epsilon_{W_4}$ is $0$ or $1/2$ according as $r$ is even or odd. The varying pair of polynomials is $I_f I_r,I_{f-1}I_r$, and $t=1$ on a string. For $f<2b+3$ decompose $R$ instead, including $R=I_1$ for the empty box. Then the pair is $I_g I_r,I_{g-1}I_r$, $t=\min(g,r)$, and $2\epsilon_5=r\bmod 2$.

There is one grouping of strings. If $(b,e,f,g)=(4,3,5,5)$ and $o=0$, combine each $I_3$ of $R$ with a distinct $I_5$ and test the sum. This is possible: either $R=I_1$ or its first factor has order $k\ge5$. Resolving the rest into strings $I_l$ gives
\[
 I_k I_l=I_{|k-l|+1}+I_{|k-l|+3}+\cdots+I_{k+l-1}.
\]
Whenever $I_3$ occurs here, $I_5$ occurs as well. All unused strings are tested separately.

Write $d=f$ in the three-index test and $d=g$ in the four-index test, locally in this reduction. We use twice the actual shifts in the certificate, with bounds
\[
 |2u|\le2,\quad |2v|\le5,\quad |2w|\le7,\quad |2z|\le12
\]
where the last test is needed only for four indices. Thus the two functions required, at doubled argument $x$, are
\[
 \max\!\left(0,\min\!\left(d-i,r,\frac{d-i+r-|x|}{2}\right)\right),
 \qquad i=0,1,\quad |x|\le28.
\]
For the largest bound here, $J$ requires doubled displacement at most $11$, followed by convolution with at most $e-1+f-1\le15$ further units of degree in the four-index case. In the three-index case only $e-1$ is added. The other evaluations have bounds at most $2+(e-3)+2(b-1)+(f-1)\le21$ for $A$, at most $1+2b-2+f-1\le16$ for $G,Q$, and at most $2+m+h+d'-4\le19$, $5+h+d'-3\le19$, $7+d'-2\le15$ for the first three widths in the four-index case. Here $m+h+d'=e+b+f\le21$, $h\le7$ and $d'\le10$. For the three-index case omit the variable factor $f$ from the convolution bounds.

Fix both parities. It suffices to check $d\le33$, $1\le r\le d+31$, and the direction adding one to both functions at every argument used. For this direction add zero to $t$ in the three-index case and one in the four-index case. Indeed:
\begin{itemize}
\item If $r>d+31$, replace $r$ by $d+30$ or $d+31$ of its parity. Both windows are flat and unchanged.
\item If $d>33$ and $r<d-30$, both functions equal $r$. Replace $d$ by $32$ or $33$ of the same parity and $r$ by $1$ or $2$ of its parity. Add back the common constant removed.
\item In the remaining cases with $d>33$, decrease $d$ and $r$ together to $d=32$ or $33$ while preserving parity. The smaller $r$ is at least two. The affine term in the minimum stays positive on the specified window, so both functions decrease by the same amount.
\end{itemize}
Every feasibility test uses the same or a shorter side order in the reduction. For the constant direction use the same indices, applying the finite central formula for each balance. Taking the larger of the two bounds for $M$ separately on each summand is also valid, since the sum of maxima dominates the maximum of the sums.

Here is the full finite test. Fix $b,e,o$. If $f\ge2b+3$, group by the parity of $f$ alone. Otherwise fix $f$ and group by $g$ if $g<2b$, by the parity of $g$ if $g\ge2b$. Keep one list of shifts per group. In the three-index case range over $2b+3\le f\le33$. In the other case range over the odd $f$ with $e\le f<2b$ and $f=2b,2b+1,2b+2$, with $f\le g\le33$, excluding even $g<2b$ and the previously treated $f=3,\ g<2b-1$. For each row use the indicated range of $r$ and the parity giving $o$. For $d=32,33$ include the constant direction. In each group:
\begin{enumerate}
\item Check $r_0\ge l_0$ and \eqref{eq:smallprice} on the generators.
\item List feasible shifts within the stated bounds which satisfy \eqref{eq:smallmark} on every generator. Start with $l$ marked reachable.
\item In lexicographic order of the shifts, mark a tuple reachable if its value \eqref{eq:smallxi} minus that of a reachable predecessor is at most $2J$ on every generator. Apply the same test last to $r$.
\end{enumerate}
Here $r$ in the last step denotes the rank bound, not the string length. For example, for $(b,e,o)=(3,3,0)$ and $f\ge9$ odd, the doubled tuples $(1,-1,-1),(1,-1,1)$ suffice. The counts are
\[
\begin{array}{c|rrrrr}
 (b,e)&(3,3)&(3,5)&(4,3)&(4,5)&(4,7)\\\hline
 \text{groups}&28&22&36&30&22\\
 \text{rows}&8354&6900&9313&7932&6515\\
 \text{unreached endpoints}&0&0&0&0&0 .
\end{array}
\]
The supplied lists bypass the search in steps 2 and 3: check only their feasibility, mark inequalities, and forward differences. There are $39\,014$ rows including $116$ constant directions and the single grouping described above. The lists have at most sixteen intermediate tuples. Each comparison has the same direction on all generators in its group, so addition proves it for the original box. This excludes a switch between the two peaks.

\section{Rectangular grids in dimension three}\label{sec:triples}

We prove Theorem~\ref{th:three}. When $a=2$, the binary-factor formula of \cite{Prev} subtracts the ordinary width $b$ of the $b$ by $c$ rectangle from $bc$. If all three orders are odd, the central coefficient of $[a-2][b][c]$ is
\[
        (a-2)b-\lfloor t^2/4\rfloor .
\]
Indeed the central window of length $c$ on $[a-2][b]$ omits two equal triangular tails, each of length $\max(0,(a+b-c-3)/2)$. As the two remaining peak coefficients are $b-1$ and $1$, Theorem~\ref{th:odd} gives \eqref{eq:three}.

Assume henceforth $a\ge3$ with at least one even order, and put
\[
 N=abc/2,\quad H=\left\lfloor\frac{ab-\lfloor t^2/4\rfloor}{2}\right\rfloor,
 \quad A=\frac{[a-2][b][c]}{1+z},\quad F=[b-1][c],\quad G=[c-1].
\]

\subsection{The two ranks}

Set $q=\ell(A)$, $A_j=A[q+j]$ for $j=0,1$. The two parity maxima of $A$ occur at $q,q+1$. For even degree, cancel $1+z$ from an even string $[2h]$, leaving $[h]_{z^2}$. The other product has even degree, so its two parity subsequences are symmetric unimodal and stay so after this convolution. For odd degree there is another even string $[2l]$. The coefficients of $[h]_{z^2}[2l]$ are those of $[h][l]$ each repeated twice, giving ordinary symmetric unimodality after multiplication by the remaining string.

The two peak excesses in \eqref{eq:parh} are $A_0+b,A_1+b$. For $w=q+1$ choose the suffix sums at $u(F),u(G)$, and for $w=q+2$ choose $\ell(F),\ell(G)$. The real centers of $w$ and the two suffix indices have consecutive differences $(a-1)/2,(b-1)/2$. These choices are feasible: the first difference after rounding is between $0$ and $a-1$, including $a=3$ when the first two centers have identical fractional parts, and the next two coordinates are in range.

For clarity let $K_i$ count sites of color $i$ in the $(a-2)$ by $b$ rectangle. If $c\ge a+b-2$, $A_j=K_{(q+j)\bmod2}$. Otherwise $t=a+b-c-2\ge1$, $m=\lfloor t/2\rfloor$, $q=c+m-2$, and
\[
 A_j=K_{(q+j)\bmod2}
       -\left\lfloor (m+j)^2/4\right\rfloor
       -\left\lfloor (t-m-j)^2/4\right\rfloor .
\]
To see this, expand $[c]/(1+z)=(1-z^c)/(1-z^2)$. The two omitted tails, reflecting the upper one, sum the coefficients of $[a-2][b]$ at $l-2,l-4,\ldots$, for $l=m+j,t-m-j$. These lie in the initial triangular region since $t\le a-2$. Each sum is $\lfloor l^2/4\rfloor$. For odd $t$ the rectangle is balanced and each total loss is $m(m+1)/2$. For even $t>0$ the losses are $\lfloor m^2/2\rfloor,\lceil m^2/2\rceil$. In the unbalanced case $c$ is even and $q\equiv m\pmod2$. This gives
\[
 b+\min(A_0,A_1)=H,\qquad |A_0-A_1|\le1,\qquad H\ge b+1 .
\]
The construction of Section~\ref{sec:height} gives the desired lower bound.

Let $\sigma$ be the sum of the central coefficients among $F,G$ with half-integral centers. Put $\gamma=1$ for even $\deg A$ and $2$ otherwise. From \eqref{eq:parrank} the two ranks are
\[
 L=(N+1-\gamma A_0-b+\sigma)/2,\qquad R=L+A_0-\sigma .
\]
Indeed $A(1)+F(1)+G(1)=N-1$. Write $l=\min(L,R)$, $h=\max(L,R)$. From $1\le A_0\le H-b+1$ and $0\le\sigma\le b$,
\[
 h-l<H,\qquad N/2-H<l\le h\le N/2+H/2 .
\]
When $\gamma=2$ there are exactly two even orders, $A_0=A_1=H-b$ and $\sigma\le b-1$, giving $h\le N/2$.

\subsection{A test on the halved box}

Suppose the separation is at least $k=N-H+1$. Since $H\le N/c\le N/4$, we have $3k>2N-1$ and $1\le l\le h<k$. Apply Corollary~\ref{cor:chain} to $[l,h]$ and Lemma~\ref{lem:slices} with the smallest even order $2r$, reflecting that coordinate first if necessary. At $L,R$ the two sorts of Lemma~\ref{lem:sort} are respectively forbidden, in one order or the other, by the two peak bounds and Proposition~\ref{prop:root}. Hence the two ends must exchange the strict inequalities of \eqref{eq:sign}. This is impossible at adjacent ranks: one slice profile is at least the identity, the other at least the identity minus one, and just one size increases by one. In particular $h-l\le1$ suffices for a contradiction.

At a rank where neither strict inequality holds we can close the chosen axis as in Section~\ref{sec:ends}. Thus it suffices to prove $\Delta_D(s)\ge H$ for every $s\in[l,h]$, where $D$ has sorted orders $u\le v\le w$ obtained by replacing $2r$ by $r$. Put $Y=[u][v][w]$. A sufficient test is a coefficient of size at least $H$ at displacement $\rho$ from its center, where
\[
 \rho=\begin{cases}
 1 &\deg Y\text{ even},\\
 1/2 &\deg Y\text{ odd and }\gamma=2,\\
 3/2 &\deg Y\text{ odd and }\gamma=1.
 \end{cases}
\]
Indeed for an integral center the relevant ranks then end on the middle layer or the preceding one. For a half-integral center they end on the central pair, only the left one when $\gamma=2$. Apply Lemma~\ref{lem:match} to that layer and its successor.

Set $j=u+v-w$. The loss from $uv$ at displacement $\rho$ is at most
\[
 E(j,\rho)=T((j-1)/2+\rho)+T((j-1)/2-\rho),\qquad
 T(x)=x_+(x_++1)/2 .
\]
These two triangles bound the omitted portions of a $u$ by $v$ rectangle, even if truncated by a side. For $j<0$ the loss is zero. For $j=0,\ldots,5$ the respective upper bounds are $1,1,3,3,6,7$, and for $j\ge0$ the loss is at most $j^2/4+2$.

Suppose $2r$ occurs as $a$ or $b$ and $r\ge5$. Here $uv=ab/2$, $j=a+b-c-r\le r$ and $t\ge\max(0,j+3,2j-2)$. Hence
\[
  uv-H=\lceil\lfloor t^2/4\rfloor/2\rceil\ge E(j,\rho)
\]
by the six bounds above and $(j-1)^2/2\ge j^2/4+2$ for $j\ge6$.

If only $c=2r$ is even, put $\delta=ab/2-H$. For $r\ge b$ we have $uv=ab$, $j\le a$, and $a^2/4+2\le ab/2$ suffices. Otherwise put $d=c-b\ge1$ and $s=a-r$. Now
\[
 uv-H=ad/2+\delta,\qquad j=s+d\le\min(a,r).
\]
For $s\le0$ one has $j\le d$. If $j\le1$ the loss is at most one. For $j=2$ use $ad\ge6$. For $j\ge3$ use $j^2/4+2\le j^2/2\le ad/2$. For $s>0$, $r\ge5$,
\[
 E(j,\rho)-ad/2\le s^2/4+2-d(2r-d)/4\le s^2/4-1/4 .
\]
Since $d\le r-s$, $t\ge2s-2$ and $\delta\ge(s-1)^2/2$. This suffices except possibly at $s=2$. For $s=2,d=1$ we have $t=r-1\ge4$ and $\delta\ge2$. For $d\ge2$, $d(2r-d)\ge16$ suffices.

\subsection{The three small even orders}

Let $r=2,3,4$. If $b\le2r$ and $j\ge0$, it suffices to examine $3\le a\le b\le2r$, $b\le c\le3r$: either $c=2r$ or $c\le a+b-r$. Retain triples of smallest even order $2r$. The following are all failures of the coefficient test. The last column uses \eqref{eq:ordinary} directly. To reproduce the table, sum one for each $0\le x<u$, $0\le y<v$ with $0\le\deg(Y)/2+\rho-x-y<w$ to test the coefficient. For a failure, take the first $s$ sites in ordinary Hales order and count their outside neighbors for $l\le s\le h$.
\[
\begin{array}{c|c|r|c|r}
 (a,b,c)&(u,v,w)&H &[l,h]&\min\Delta_D\\\hline
 (3,3,4)&(2,3,3)&4 &[7,9]&5\\
 (3,4,4)&(2,3,4)&6 &[9,10]&6\\
 (3,4,5)&(2,3,5)&6 &[13,14]&6\\
 (4,4,4)&(2,4,4)&7 &[14,15]&8\\
 (4,4,5)&(2,4,5)&8 &[15,18]&8\\
 (4,4,6)&(2,4,6)&8 &[22,23]&8\\
 (6,6,6)&(3,6,6)&16 &[49,54]&17\\
 (7,8,9)&(4,7,9)&26 &[114,131]&27\\
 (8,8,8)&(4,8,8)&27 &[118,131]&28\\
 (8,8,10)&(4,8,10)&30 &[149,164]&31
\end{array}
\]

When $b>2r$, necessarily $a=2r$. Put $d=c-b$. We need only $0\le d\le r$ since $j=r-d$. Substitution in $E(j,\rho)$ and $uv-H=\lceil\lfloor(2r-d-2)^2/4\rfloor/2\rceil$ leaves $(r,d)$ in
\[
 (2,0),\ (2,1),\ (2,2),\ (3,0),\ (4,0),\ (4,2).
\]
Here a block of a layer means the sites with a given first coordinate.

For $r=2$, $d=0,2$, one has $A_0=b$ and $\sigma\in\{b-1,b\}$, so $h-l\le1$. If $d=1$, $2L=N+1-3b+\sigma$, $2R=N+1-b-\sigma$, with $\sigma\in\{0,1\}$. In $(2,b,b+1)$ the final block at weight $b-1$ and the first at weight $b$ have length $b$ each and together contain $[L,R]$. They have suffix weight $b-1$, so \eqref{eq:ordinary} gives at least $b+(b-1)+1=H$.

For $r=3,d=0$, $H=3b-2$, $A_0=2b-2$, and $2R-N$ is $0$ or $-1$. The layer of weight $b$ in $(3,b,b)$ has size $3b-2$, and its first half contains $[L,R]$ by the rank formulas. The first two blocks have lengths $b-1,b$ at suffix weights $b-2,b-1$. The first two terms in \eqref{eq:ordinary} already give $(2b-1)+(b-1)=H$.

For $r=4,d=2f$, $f=0,1$, we have $H=4b-5+3f$, $A_0=3b-4+2f$ and $\sigma\in\{b-1,b\}$. In $(4,b,b+2f)$ the two layers of weights $b+f,b+f+1$ have size $H+1$ each. The first contains $L$, and there the coefficient test with the next layer suffices. In the second we use at most $(b-2+2f)/2$ places, covered by its first block at suffix weight $b+f-2$, of length $b+f-1$. The first two terms of \eqref{eq:ordinary} give at least $(3b-3+2f)+(b-1)\ge H$. This completes the proof of Theorem~\ref{th:three}.

\section{Matching diagonals to pairs of balls}\label{sec:slots}

We turn to Proposition~\ref{prop:rectangle}. The difficulty already appears in a $4$ by $6$ rectangle. The layers $x+y=3$ and $x+y=4$ both have length four. On the latter layer, moving the singleton $(0,4)$ to $(3,1)$ increases the number of its neighbors on the former from one to two. Thus the square argument based on minimizing each shadow separately fails. We shall redistribute points among layers, keeping the order of \emph{all} nested inputs.

When $p=2$ project the color onto $y$ and replace it by an initial interval. The projected neighborhood is the closed path neighborhood, whose size is minimized by the interval and whose image is again an initial interval. This proves all assertions for $p=2$. Now let $4\le p=2r<q$ be even. Put $P=p-1$, $Q=q-1$, $D=P+Q$ and $M=pq/2$. On color $e\in\{0,1\}$ use the two coordinates
\[
     s=x+y\equiv e,\qquad d=P-x+y\equiv1-e\pmod2.
\]
We call the level sets of $s$ layers, and those of $d$ diagonals. Their respective lengths are $n_s,m_d$, both given at $j$ by $\min(p,j+1,D-j+1)$. Sums and intervals on either list have step two. Let $a_d$ be the number of sites of the input on diagonal $d$.

\subsection{The matching rank}

For each layer index $t$, take the ball $s\le t$ on the given color and its reflection $s\ge D-t$. They have the same size $B_t$. Write $L_t(j),R_t(j)$ for their respective counts on $d\le j$. In each ball list the values of $d$ in increasing order with repetitions. Pair the two lists in order. Each pair is an interval $[l,u]$, called a slot. Indeed $R_t\le L_t$: on $d\le D/2$ the smallest $s$ is $|P-d|$, no larger than $|Q-d|$ on the reflected diagonal, and their lengths agree. Summing, and using reflection for the other half, gives the inequality.

Match each input point to at most one slot containing its diagonal value, with distinct slots for distinct matched points. Let $r_t(a)$ be the maximum number matched. With ranks at negative indices set to zero, put
\[
       z_t(a)=r_t(a)-r_{t-2}(a).
\]
On each layer $s=t$ we take the $z_t(a)$ sites of least $y$. This defines $C$ once we know that the increments are between zero and $n_t$.

For the point $(0,4)$ in the example above, $d=7$. At radius zero the unique slot is $[3,5]$. At radius two the slots are
\[
               [1,3],\quad[3,5],\quad[3,5],\quad[5,7].
\]
The point is first matched at radius two, so it goes to $(2,0)$. Its three neighbors have diagonal values $6,6,8$. The slots at radius one are $[2,4],[4,6]$, matching just one. At radius three there are two copies of $[4,6]$ and a slot $[6,8]$, so all three can be matched. Their images are therefore $(1,0),(3,0),(2,1)$, precisely the neighbors of $(2,0)$. The two radii work together to repair the failed single-layer comparison.

There is a useful symmetry. A choice of $B_t$ sites fills all the slots if and only if its counts on $d\le j$ lie between $R_t(j)$ and $L_t(j)$ for every $j$. The bounds are necessary, and pairing the chosen sites to slots in sorted order proves sufficiency. Any matched subset extends to such a choice by augmenting paths on the full rectangle, since the first ball itself fills the slots. Thus $r_t(a)$ is the maximum intersection of the input with a full choice. The complementary choices are exactly the full choices for $D-t-2$, by the cumulative bounds. It follows that
\begin{align}
 r_t(a)&=|a|-(M-B_t)+r_{D-t-2}(m-a),\nonumber\\
 z_t(a)&=n_t-z_{D-t}(m-a),\label{eq:slotdual}
\end{align}
where $|a|=\sum_d a_d$. Consequently $C$ commutes with taking the complement followed by reflecting both coordinates: reversing the diagonal list leaves every matching rank unchanged.

\subsection{Coverage and inclusion}

For a set $X$ of diagonal indices let $w_t(X)$ count the slots hitting it. The matching theorem gives
\begin{equation}\label{eq:slotmin}
 r_t(a)=\min_X\bigg\{\sum_{d\notin X}a_d+w_t(X)\bigg\}.
\end{equation}
In a minimum vertex cover, as soon as a point is left out of the cover, all slots incident with it must be covered, and the same diagonal can be left out altogether. This proves the formula. A gap is a maximal interval $[i,k]$ of indices outside $X$, including possible end gaps. The slots missed by $X$ are counted by
\[
 B_t-w_t(X)=\sum_{[i,k]\ {\rm gap}}[R_t(k)-L_t(i-2)]_+,\qquad [a]_+=\max(a,0).
\]

We interpolate from $t-2$ to $t$ by giving the added layers weight $\theta\in[0,1]$. Drop the subscript $t$ on $B,L,R,w$ for the interpolated quantities, defining $w$ by the same positive-part formula. Equivalently the two lists are paired at equal real ranks in $(0,B]$, and $w$ is the measure of slots hit. In particular $w$ is submodular, meaning
$w(X\cup Y)+w(X\cap Y)\le w(X)+w(Y)$.

\begin{lemma}\label{lem:covchange}
Up through $t=D/2+1$, the increase in coverage between any earlier and later parameters on one parity is increasing under inclusion of $X$.
\end{lemma}

\begin{proof}
For $t\le D/2+1\le Q$ the new layer has diagonal interval $J_t$ and its mate has interval $J_t+\lambda_t$, where
\[
 J_t=[|P-t|,P+t],\qquad \lambda_t=Q-P-2(t-P)_+ .
\]
In a gap $[i,k]$ put $U=R(k)-L(i-2)$. If $k-i<\lambda_t$, all layers up to this one have translation at least $\lambda_t$, so their contributions to $U$ are nonpositive. Otherwise
\[
   \frac{dU}{d\theta}=|J_t\cap[i,k-\lambda_t]|.
\]
At all regular parameters the derivative of $[U]_+$ is this count if $U>0$ and zero otherwise. When the cut set grows, a gap shrinks or breaks into separated subgaps. Positivity of $U$ on a subgap implies positivity on the containing gap. The counting intervals for the subgaps are disjoint, even at $\lambda_t=-2$, since consecutive subgaps have at least one index separating them. The total derivative of the missed measure can therefore only decrease. Integration proves the lemma.
\end{proof}

If $a\le b$ entrywise and $t\le D/2$, take minimizing cuts at $(a,t-2)$ and $(b,t)$. Use their intersection for $(a,t)$ and their union for $(b,t-2)$. By submodularity and Lemma~\ref{lem:covchange}, the sum of coverage terms does not increase. The same holds for the input terms. Thus $z_t(a)\le z_t(b)$, and \eqref{eq:slotdual} proves this on the other half as well. The empty and full inputs give increments $0$ and $n_t$. Finally, the last slots are singletons matching the entire rectangle on that color, so $\sum z_t(a)=|a|$. This proves validity, inclusion and preservation of size.

\subsection{Two monotonicity properties of the rearrangement}

For every horizontal strip $T=\{y\le h\}$ on the given color we have $C(T)=T$. Indeed its sites on diagonal $d$ satisfy $s\le P+2h-d$. Of the two counts on this diagonal, in the strip and in the lower ball, the smaller counts exactly their intersection. The sum of these minima is a lower bound on the rank of the strip by matching the intersection to its own lower slots. The cut $d\le P+2h-t$ in \eqref{eq:slotmin} gives the same upper bound: its incident slots are exactly those whose left endpoints are in the cut. Thus the layer counts are unchanged, and the strip is already initial on each layer.

For any input $S$, $C(S\cap T)\subseteq C(S)\cap T$. The number of points at height at most $h$ can only increase, so $\sum y$ can only decrease. For given diagonal counts the input of least $\sum y$ is unique, taking the lowest sites on each diagonal. All inputs with those counts have the same output. Hence equality requires the input to be already initial on the diagonals. Also $\sum s$ can only decrease since every input site with $s\le t$ can be matched to its own lower slot at $t$. Equality of both sums forces equality of all layer counts and then equality of the sets, by minimality of $\sum y$ within the layers. Thus any change strictly decreases $(\sum y,\sum x)$ lexicographically. Fixed sets are initial on both families of lines, as required.

\section{Small neighborhood excess on a band of diagonals}\label{sec:tolls}

The remaining assertion is the simultaneous neighborhood inclusion. We first establish the estimates that prevent a cut and a neighboring cut from crossing. Let $a_d$ count a set on color $e$ as before. Let $b_d$, on the alternating indices, count a superset of its neighbors. The dual pair is $(m-b,m-a)$, since every neighbor of a site left out of the second set is left out of the first. Put
\[
       H=|b|-|a|.
\]
We will also use the estimates for auxiliary vectors. Only the following local conditions on the pair and its dual are needed.

\begin{enumerate}
\item A positive count $a$ on a diagonal forces at least $a+1$ on a longer neighbor, and at least $a$ on a neighbor of the same length. On a shorter neighbor it forces at least $a$, except that a full row forces $a-1$. At an outside end use zero for a missing neighbor.
\item A positive partial row with both neighbors of the same length as itself forces a strict gain on at least one of them. Two equal positive partial rows with a common neighbor, all three of the same length, force a strict gain on the common neighbor.
\end{enumerate}
These follow from the alternating path between adjacent diagonals. In the equal-length case, equality for a nonempty proper subset requires a consecutive segment starting at the endpoint on the selected side. The two paths in either test require opposite ends.

\subsection{Estimates on a run}

Break the positive $a$ counts into runs of consecutive indices on their parity. Each run is assigned its adjacent $b$ counts, disjoint across runs. Within one run, relabel these counts in order as $a_1,\ldots,a_n$ and $b_0,\ldots,b_n$. Put $h=\sum b_j-\sum a_j$, $u_j=b_j-a_j$, $v_j=b_{j-1}-a_j$. Direct summation gives
\begin{equation}\label{eq:bandidentity}
 h=b_0+\sum u_j=b_n+\sum v_j,\qquad
 a_i=h-\sum_{j\le i}v_j-\sum_{j\ge i}u_j .
\end{equation}
A negative $v_j$ is $-1$ and requires a full row on $d\le P$. A negative $u_j$ requires a full row on $d\ge Q$. Positive rows on $d<P$ have $u_j\ge1$, and those on $d>Q$ have $v_j\ge1$.

If the run contains no full row, all differences are nonnegative. On color $e=0$ one has $u_j+v_{j+1}\ge1$ for $j<n$. Either one of the steps is to a longer row or both are within the plateau $[P,Q]$, where the second local condition applies if both differences vanish. On color $e=1$ one has $u_j+v_j\ge1$, since $d$ is even and hence distinct from $P,Q$.

Write $T(z)=z(z+1)/2$ for $z\ge0$. For $0\le l<h$ take the first and last indices with $a_i\ge h-l$, if present. Between and including them \eqref{eq:bandidentity} allows at most $\min(l,h-b_0)$ from the $u_j$ and at most $\min(l,h-b_n)$ from the $v_j$. Thus at most $\min(l,h-b_0)+\min(l,h-b_n)+1-e$ entries reach that level. Summing gives
\begin{equation}\label{eq:runbound}
 \sum a_j\le h(h-e)-T((b_0-1)_+)-T((b_n-1)_+).
\end{equation}

Suppose a run contains a full row, but has no pair of full rows with one at $d\le P$ and one at $d\ge Q$. If the run reaches the plateau then $h\ge r$. In fact at a full $d\le P$ with no full row on the far side, \eqref{eq:bandidentity} gives
\[
 h\ge d+1-\#\{a\text{ indices }\le d\}
       +\#\{a\text{ indices in }[d,P)\}=r,
\]
where we count all indices of the prescribed parity. The reverse argument works from the other end. At a full interior row of the plateau at most $r$ negative differences are available, all on one side.

In a run confined to $d<P$ we have $h\ge n+b_0$ and $a_i\le h+i-(n-i+1)$ by \eqref{eq:bandidentity}. Thus $\sum a_j\le nh\le h^2$. The reverse holds on $d>Q$. If neither extreme index $0,D$ is occupied then $\sum a_j\le h(h-1)$ in these two cases, since the outer neighbor contributes at least one. We record two refinements.
\begin{itemize}
\item On $d>Q$, with $D$ absent, $\sum a_j\le h(h-e)-T(a_n-1)$. Indeed $n\le h-b_n$, $b_n\ge\max(1,a_n-1)$ and $h\ge a_n$. For $a_n\ge3$ use $a_n(a_n-2)\ge T(a_n-1)$. For $a_n=2$ and $e=1$ we have $b_n\ge2$ since the last diagonal has odd length and is partial.
\item A run ending at $k<P$ with any full row has $h$ at least the total number of possible $a$ indices up to $k$. Apply the preceding count at a full row $d$ with $[d,P)$ replaced by $[d,k]$.
\end{itemize}

\begin{lemma}\label{lem:alternative}
If $H<r$, at least one of the original and dual pairs has the following property. Every run either has no full row or is confined to $d<P$ or to $d>Q$. In that orientation $H\ge0$, $|a|\le H^2$, and if $0,D$ are unoccupied then $|a|\le H(H-e)$ with $e$ the input color in that orientation.
\end{lemma}
\begin{proof}
Call an index special if its count in the alternating list of $a$ and $b$ is zero or full. A zero gives a break for $a$, since a zero at a $b$ position forces both adjoining $a$ counts to vanish. A full count gives a break for the dual. A break on $[P,Q]$ precludes any run in that orientation having full rows on both sides. Thus all its runs have nonnegative excess, and the preceding estimates apply since each run has $h\le H<r$.

Otherwise take the closest special index on each side of the plateau, possible since $0,D$ are special. If their types agree, the orientation with breaks there has only partial rows between them and has runs confined to one slope outside. If the types differ, reverse the list if needed so that a full at $j<P$ comes before a zero beyond $Q$. The latter break separates off only runs on the outer slope, with nonnegative excess. If $j$ is an $a$ index its run reaches the plateau and has no full row at or beyond $Q$. It costs at least $r$, and the earlier runs are on the rising slope. If $j$ is a $b$ index, pair the $a$ entries on its left with their left neighbors and those on its right up to the break with their right neighbors. The entries strictly between the special indices are positive and partial. Hence
\[
 H\ge j+1-\#\{a\text{ indices }<j\}
              +\#\{a\text{ indices in }(j,P)\}=r .
\]
This excludes different types. The estimates add by superadditivity, and unused $b$ entries can only increase $H$.
\end{proof}

\subsection{Comparison with a ball}

For $0<\theta<1$ the weighted lower-ball count on $d$ is
\[
 l_d=l_d(t,\theta)=\min\{m_d,\max(0,(t-|P-d|)/2+\theta)\}.
\]
Write $\rho_d=l_{D-d}$ for the upper count. Use primes for $t+1$ at the same parameter. Put $f_d=l'_{d+1}-l_d$ for $d<D$. On $d<P$ one has $0\le f_d\le1$, with the positive entries forming a terminal interval. On $P\le d<Q$ we have $f_d=0$, and on $d\ge Q$ we have $-1\le f_d\le0$.

\begin{lemma}\label{lem:triangle}
Suppose $a$ is supported on $[i,k]$, neither extreme index is occupied, $k<D$ and $a_k>l_k$. Suppose every run has the property in Lemma~\ref{lem:alternative} in the given orientation. Then it is impossible to have both
\begin{equation}\label{eq:bandcontr}
 |a|>\sum_{d=i}^k l_d,\qquad H<\sum_{d=i}^k f_d .
\end{equation}
\end{lemma}
\begin{proof}
The run bounds give $H\ge0$. The second inequality forces at least $H+1$ positive $f_d$ on the rising side, so $H\le r-1$. The size bound excludes $H=0$. If $k<P$, the final run cannot contain a full row by the last refinement above. By \eqref{eq:runbound} the total is at most $H(H-e)-T(a_k)$, since the next diagonal is longer. For $k\ge P$ the bound is $H(H-e)-T(a_k-1)$ by \eqref{eq:runbound} or the first refinement.

When $k<P$, the last $H+1$ rising entries give $l_k\ge H-1$ and $\sum l_d\ge T(H-1)$: the first raw count exceeds $-1$, each step adds one and the cap increases by two. Since $a_k\ge H$, this contradicts the first inequality. For $k\ge P$, the last rising index is $P-2+e$. Its raw count is at least $H-1$. Through $k$ the $l_d$ therefore dominate the corresponding part of the integer triangle
\[
       \big[H-e/2-|d-P|/2\big]_+.
\]
This has height $H$ at $P$ for $e=0$, and height $H-1$ at both $P-1,P+1$ for $e=1$. The cap lies above it since $2H\le p-2$ and $D\ge2P$. All positive entries on the left lie at or after $i$. The full sum is $H(H-e)$, and the omitted right tail is at most $T(\lfloor l_k\rfloor)$. This again contradicts \eqref{eq:bandcontr}.
\end{proof}

\section{Optimal cuts at adjacent radii}\label{sec:interp}

For $X$ a set of diagonal indices consider the cost
\begin{equation}\label{eq:rawcut}
 \Phi(a,t,\theta;X)=\sum_{d\notin X}a_d+
     \sum_{[i,k]\ {\rm run\ of}\ X}\big(L(k)-R(i-2)\big).
\end{equation}
The second term is $B-\sum_{\rm gaps}U$ in the notation of Lemma~\ref{lem:covchange}. Thus the cost uses the full signed gaps. Replacing $U$ by $[U]_+$ gives the coverage cost. The minimum and the largest minimizer are unchanged, since any gap with $U<0$ can be filled without increasing the coverage cost, and filling it strictly decreases the signed cost.

Both costs are submodular. For \eqref{eq:rawcut} the second term equals $\sum_{d\in X}l_d$ plus a nonnegative charge $L(i-2)-R(i-2)$ for each run start $i$, which is submodular by inspecting two consecutive indices. In particular the smallest and largest minimizers exist. Reversing the diagonal list preserves the problem with reversed counts. With $v=D-t$, $\eta=1-\theta$, complementation gives
\[
 \Phi(m-a,v,\eta;X^c)=\Phi(a,t,\theta;X)+M-|a|-B .
\]
Indeed the two new diagonal counts are $m_d-\rho_d,m_d-l_d$. The identity follows by summing over runs and gaps.

\begin{lemma}\label{lem:cut}
Let $0\le t<D$, $0<\theta<1$, and let $a,b$ be the counts of an input and a superset of its neighborhood, respectively, with $a$ of color $t\bmod2$. Let $X$ be the smallest minimizer of \eqref{eq:rawcut} for $a$ at $t$, and $Y$ the largest for $b$ at $t+1$, with the same $\theta$. Each in-range neighbor $d\pm1$ of an index $d\in X$ belongs to $Y$.
\end{lemma}

\begin{proof}
Let $Z=Y^c$. It is the smallest minimizer for $m-b$ at $v-1$ and parameter $\eta$. In the alternating list mark all indices in $X$ or $Z$. Suppose a maximal consecutive interval of marked indices has length at least two. We can reverse the list, and we can replace $(a,b)$ by the dual pair, which interchanges $X,Z$ and uses radii $v-1,v$ with parameter $\eta$.

\smallskip
\noindent\textit{An even number of marks.}
Orient the interval with $X$ first, $Z$ last. Its consecutive pairs are $d,d+1$ for $d=i,i+2,\ldots,k$. The $X$ run ends at $k$. Removing a suffix $j,\ldots,k$ saves at least the corresponding sum of $l_d$ in the run term of \eqref{eq:rawcut}. Indeed equality holds unless the whole run is removed, in which case the start charge is also saved. The $Z$ run starts at $i+1$, so removing one of its prefixes saves at least the corresponding sum of the dual upper counts $m_d-l'_d$. Since both are smallest minimizers,
\[
 \sum_{d=j}^k a_d>\sum_{d=j}^k l_d,\qquad
 \sum_{d=i}^j b_{d+1}<\sum_{d=i}^j l'_{d+1}\qquad(i\le j\le k).
\]
Put $u_d=b_{d+1}-a_d$. Then $\sum_{i\le d\le k}(u_d-f_d)<0$. The middle portion $P\le d<Q$ has $u_d\ge0=f_d$. Thus either the initial portion $d<P$ or the final portion $d\ge Q$ has negative sum. In the latter case take the dual and reverse the list. The summand at $D-d-1$ is unchanged since both differences acquire the same correction $m_d-m_{d+1}$. We may therefore assume negativity on the initial portion.

Take the last nonnegative partial sum ending before the end of this initial portion, allowing the empty sum. Write $j$ for the next index. All partial sums from $j$ through the initial portion are negative, as is the sum from $j$ through $k$. In particular $u_j<f_j\le1$ on the rising side. This forces $a_j=b_{j+1}=0$ by the expansion rule. Restrict the input to $[j,k]$, taking its actual neighbors. These lie between $j+1$ and $k+1$, and the excess is at most $\sum_{d=j}^k u_d$. Thus \eqref{eq:bandcontr} holds on the restricted band and $a_k>l_k$.

No input row through $P$ in this band can be full. If $d$ were the first such full row, the reverse differences are nonnegative before it, giving
\[
 d\le b_{d-1}\le\sum_{w=j}^{d-2}u_w<(d-j)/2 .
\]
So no run has full rows on both slopes. The run estimates then give nonnegative excesses and preclude a run with a full row reaching the plateau, since the total is less than $r$. Lemma~\ref{lem:triangle} gives the contradiction.

\smallskip
\noindent\textit{An odd number of marks.}
Interchange the two problems if necessary so the interval begins and ends in $Z$. Its $X$ indices $[i,k]$ are a whole run, with $1\le i\le k\le D-1$. Removing that run and adding $[i-1,k+1]$ to $Y$, respectively, give
\begin{align}
 \sum_{d=i}^k a_d &> W=L(k)-R(i-2),\nonumber\\
 \sum_{d=i-1}^{k+1} b_d &< W'=L'(k+1)-R'(i-3).
 \label{eq:straddle}
\end{align}
Merging with neighboring $Y$ runs could only decrease the cost of the addition. Trimming the ends of the $X$ run gives $a_i>\rho_i$, $a_k>l_k$.

First let $t<Q$. We give a two-ended comparison, keeping both tails of the ball. Restrict the input to $[i,k]$ and take its actual neighbors, all in $[i-1,k+1]$. Denote its size by $A$ and its excess by $H$. Then
\[
 A>W,\qquad H<W'-W,\qquad A+H<W'.
\]
Let $B,B'$ be the weighted ball sizes at $(t,\theta),(t+1,\theta)$ and define $J(j)=B-L(j)$ and $J'(j)=B'-L'(j)$. Reflection gives the exact identities
\begin{align*}
 W &=B-J(k)-J(D-i),\\
 W'&=B'-J'(k+1)-J'(D-i+1).
\end{align*}
Stepping up in $y$ injects each old tail into the corresponding new one since $t<Q$. Thus
\begin{equation}\label{eq:tailcut}
 H<W'-W\le B'-B=
 \begin{cases}
 \lfloor(t+1)/2\rfloor+\theta,&t<P,\\
 r,&P\le t<Q .
 \end{cases}
\end{equation}
The last equality follows by summing the successive layer sizes. For example in the $4$ by $6$ rectangle at $t=1$, $\theta=1/2$, $[i,k]=[2,4]$, the two ball costs are $W=1$, $W'=5/2$. The sum $f_2+f_4=1$ misses a half unit at the left boundary, which is why we compare both tails. In particular $0\le H<r$ and $B\ge H(H-e)$. Indeed for $t=2m+e<P$ the layers below $t$ contribute $m(m+e)$, and at $t\ge P$ they contribute at least $r(r-1)$. Also $W'\le B'\le B_Q$ by the same injection through radius $Q$. Hence the dual input has more than $M-B_Q=r(r-1)>(r-1)^2$ sites. Lemma~\ref{lem:alternative} gives the required run property for the restricted input itself. It has neither extreme index and has both endpoints occupied. In particular $H>0$.

For any index $j\ge P$ of this parity with $l_j<m_j$,
\begin{equation}\label{eq:triout}
 J(j)\le T(\lfloor l_j\rfloor),\qquad J'(j+1)=J(j).
\end{equation}
Beyond $j$ the raw counts fall by one at each step of two. Also $l'_{d+1}=l_d$ there, since a site with $d+1>P$ has $y>0$ and can be moved down into the previous ball. Thus the step in $y$ is bijective on the tails. The possible last diagonal $D$ is empty at $t<Q$.

By reversing the list we can assume $i+k\le D$, so $D-i\ge P$. Suppose first $k\ge P$. A single run joining both endpoints would meet the plateau and hence contain no full row. By \eqref{eq:runbound} with both endpoint deductions, using $b_0\ge a_i$ and $b_n\ge a_k$ for this run, we obtain
\[
 A\le H(H-e)-T(a_i-1)-T(a_k-1).
\]
If the endpoints lie in different runs, apply the corresponding deduction to each. For a full row in an end run use the strict-slope refinement, reflected at the left end. Superadditivity gives the same bound. Since $a_i>\rho_i=l_{D-i}$ and $a_k>l_k$, \eqref{eq:triout} gives $A\le B-J(D-i)-J(k)=W$, a contradiction.

It remains that $k<P$. Put $n=\lfloor(k+2)/2\rfloor$, the number of indices of this parity through $k$. By cancellation of the far tail in \eqref{eq:triout},
\[
 H<L'(k+1)-L(k)\le \min(n+1-e,l'_{k+1}).
\]
For the first bound pair $l_d$ with $l'_{d+1}$, gaining at most one per index and possibly the extra site at zero when $e=0$. For the second pair with $l'_{d-1}\le l_d$, taking a missing entry to be zero. Consequently $H\le n-e$, and the last run has no full row. In fact a full row at $d$ in that run would give excess at least
\[
 d+1-\#\{\text{indices through }d\}
       +\#\{\text{indices from }d\text{ through }k\}=n+1-e
\]
by \eqref{eq:bandidentity}. The raw lower count at $k$ exceeds $H-1$, since the raw count at $k+1$ in the next ball is one greater. Thus $a_k\ge H$ and $L(k)\ge T(H-1)$: the last $H$ raw counts dominate $0,1,\ldots,H-1$ and so do their caps since $k\ge2H-1$. The outer neighbor at $k+1$ is longer, so the right deduction is now $T(a_k)$. With the same left deduction as before this gives
\[
 A\le H(H-e)-T(a_i-1)-T(a_k)
 \le T(H-1)-J(D-i)\le W .
\]
This proves the contradiction throughout $t<Q$.

\smallskip
\noindent\textit{High radii in the odd case.}
Let $t\ge Q$, so $1\le v\le P$. Count the vacancies
\[
 x_d=m_d-a_d\quad(i\le d\le k),\qquad
 y_d=m_d-b_d\quad(i-1\le d\le k+1).
\]
In this paragraph $x_d,y_d$ are counts, and $x,y$ denote their totals. The $x_d$ dominate the neighbors of the $y_d$ inside $[i,k]$. At radius $v$ and parameter $\eta$, the lower ball has counts
\[
   f(j)=\min(j,v-j)+\eta\quad\text{on }d=P-v+2j,\qquad 0\le j\le v .
\]
The upper ball is its translate by $Q-P$. At $v-1$ the lower counts on $P-v-1+2j$ are
$g(j)=\min(j-1,v-j)+\eta$ for $1\le j\le v$, with $g(0)=g(v+1)=0$.

The endpoint inequalities give $x_i<l_i(v,\eta)$ and $x_k<\rho_k(v,\eta)$. Hence $i=P-v+2\alpha$, $k=Q+v-2\beta$ for integers $\alpha,\beta\ge0$. Complementing \eqref{eq:straddle} gives
\begin{equation}\label{eq:vacancies}
 x<V=\sum_{j=\alpha}^{v-\beta}f(j),\qquad
 y>V'=\sum_{j=\alpha}^{v-\beta+1}g(j).
\end{equation}
In fact $V$ is the upper cumulative count through $k$ less the lower count through $i-2$. Positivity forces $\alpha+\beta\le v$. The second identity follows in the same way.

Put $c=y_{i-1}$ and $z=y_{k+1}$. If $i\le P$, then $c\le(\alpha-1)_+$ by $x_i<\alpha+\eta$ and the gain on the longer diagonal when $c>0$. If $k\ge Q$, then $z\le(\beta-1)_+$ by reflection.

Suppose first that $i>P$. Then $w=v-\alpha<v/2$, $k\ge Q$ and $c\le w$. Indeed $x_i\le w$, and any loss toward $i$ would require a full decreasing row and give $x_i=m_i$. Now $g(j)=f(j)$ throughout $\alpha\le j\le v-\beta$, so $V'-V$ is zero if $\beta=0$ and $\beta-1+\eta$ otherwise. In both cases $x-y+z<0$. This is the sum of $x_{d+1}-y_d$ on $i-1,\ldots,k-1$. Only a full row at $d\ge Q$ permits a negative summand.

Take the first negative summand, at $d$, and let $d_0$ be the start of its consecutive positive $y$ run. Count to $d$ using backward differences, then from $d$ using forward differences at least $-1$. Since $d_0\ge P$, the sum starting at $d_0$ is at least
\[
 m_d-y_{d_0}+\#\{d_0<j\le d:j>Q,\ j\equiv d\pmod2\}
                      -(k+1-d)/2 .
\]
If $d_0>i-1$, the preceding zero row contributes at least $y_{d_0}$ by the reverse rule, making the full sum nonnegative. Otherwise the count in this display is at least $(d-\max(Q+1,i-1))/2$, so the sum is at least
\[
 (D+1-\max(Q+1,i-1))/2-w\ge0
\]
by $2w\le P$ and $2w=v+P-i$. This contradiction disposes also of $k<Q$ by reflection.

We are left with $i\le P$, $k\ge Q$. Put $m_0=\lfloor v/2\rfloor$, $e'=1-e$, and let $U_v,U_{v-1}$ denote the two weighted ball totals at $\eta$. Then $0\le\alpha,\beta\le m_0$ and
\[
 U_v-U_{v-1}=m_0+\eta,\qquad U_{v-1}=m_0(m_0-e')+v\eta .
\]
The tails removed in $V$ have sizes $J(\alpha),J(\beta)$, where $J(j)=T((j-1)_+)+j\eta$. In $V'$ they have sizes $J(A),J(B)$ with $A=(\alpha-1)_+$, $B=(\beta-1)_+$.

The point of the endpoint estimates is that the missing tails can be completed by integer triangles. Add
\[
 x_{i-2j}=c+1-j\quad(1\le j\le c),\qquad
 y_{i-1-2j}=c-j\quad(1\le j<c).
\]
Use the reflected additions at the right with $z$, and zero elsewhere. These additions fit on the strict slopes and avoid the extreme indices, by $c\le A$, $z\le B$. In each new pair the count on a longer neighbor exceeds the positive input by one, and on a shorter neighbor it stays constant. The complementary counts obey the reverse rules since adjacent lengths differ by one. The interface toward the interior was already valid, and all plateau tests are unchanged.

The totals are $X_0=x+T(c)+T(z)$, $Y_0=y+T((c-1)_+)+T((z-1)_+)$. Set $\delta=A-c+B-z\ge0$. By \eqref{eq:vacancies} and subtraction of the tails,
\[
 H_0=X_0-Y_0<m_0+\eta-\delta-\eta(\1_{\alpha>0}+\1_{\beta>0}),
 \qquad H_0\le m_0-\delta\le r-1 .
\]
Also $X_0<U_v\le r(r+1)$, so $M-X_0>(r-1)^2$. In Lemma~\ref{lem:alternative} the small input is therefore the padded $y$ vector, with neither extreme occupied. Hence
\begin{align*}
 y&\le H_0(H_0-e')-T((c-1)_+)-T((z-1)_+)\\
  &\le m_0(m_0-e')-T((A-1)_+)-T((B-1)_+)\le V'.
\end{align*}
The gain in passing from $H_0$ to $m_0$ is at least $\delta(m_0-1)$ when $m_0\ge1$, enough for both triangular differences. For $m_0=0$ they vanish. The last inequality uses $v-A-B\ge0$. This contradicts \eqref{eq:vacancies} and completes the cut comparison.
\end{proof}

\subsection{The shadow of the rearranged set}

\begin{proof}[Proof of Proposition~\ref{prop:rectangle}]
It remains to prove the neighborhood assertion. At a fixed layer $t$ the minimum of \eqref{eq:rawcut} is a continuous piecewise linear function of $\theta$. If $t\le D/2$, at any regular parameter its derivative is
\[
 |S_t(X)|,\qquad S_t(X)=
 \{j\in J_t:[j,j+\lambda_t]\cap X\ne\varnothing\},
\]
where $X$ is any minimizing signed cut. In fact the derivative of the all-selected cost is $n_t$. Each gap subtracts the number of intervals $[j,j+\lambda_t]$ lying in it, by the derivative calculation in Lemma~\ref{lem:covchange}. Even a shorter gap gives this rule: all its contributions to $U$ are nonpositive, and $U\ge0$ by optimality, so its derivative is zero. Therefore for the smallest signed minimizer $X_t(\theta)$,
\begin{equation}\label{eq:int}
        z_t(a)=\int_0^1 |S_t(X_t(\theta))|\,d\theta .
\end{equation}
The same formula holds for the largest minimizer.

For $b$ denoting the actual neighbor counts let $Y_s(\theta)$ be the largest minimizing signed cut. This cut decreases by inclusion as the parameter advances up through $s=D/2+1$. Indeed it is also the largest coverage minimizer. Apply Lemma~\ref{lem:covchange} and submodularity to the two minimizers, taking their union at the earlier parameter and their intersection at the later one. The sum cannot increase, so the earlier largest minimizer contains the later one.

For $t<D/2$, compare $X_t$ and $Y_{t+1}$ at equal parameters. If $t<P$, the new interval $J_{t+1}$ extends one step at each end with parity reversed, and the translation is unchanged. By Lemma~\ref{lem:cut}, $S_{t+1}(Y_{t+1})$ contains both unit shifts of $S_t(X_t)$. It gains at least one whenever the latter set is nonempty. If $z_t(a)>0$ this holds on a set of parameters of positive measure. Integration and integrality give $z_{t+1}(b)\ge z_t(a)+1$. For $P\le t<D/2$ we have $J_{t+1}=J_t+1$, $\lambda_{t+1}=\lambda_t-2$. For every hit $[j,j+\lambda_t]$ an adjacent witness lies in $[j+1,j+\lambda_t-1]$. Thus $z_{t+1}(b)\ge z_t(a)$.

For the reverse step, $0<t\le D/2$, we can compare \emph{all} parameter pairs. Indeed $Y_{t-1}(\phi)$ contains $Y_{t+1}(\theta)$ for every $0<\theta,\phi<1$. This is why we allowed the additional step in Lemma~\ref{lem:covchange}. Choose a regular $\theta$ for which $|S_t(X_t)|\ge z_t(a)$, possible by \eqref{eq:int}. Compare it to every regular $\phi$ for the preceding layer. If $t\le P$, both unit shifts that land in $J_{t-1}$ are covered. This is an alternating path with the longer side at layer $t$, so $z_{t-1}(b)\ge\min(z_t(a),n_t-1)$. If $P<t\le D/2$, then $J_{t-1}=J_t-1$ and $\lambda_{t-1}=\lambda_t+2$. Each hit $j$ covers $j-1$ and the available adjacent indices $j-3,j+1$ in that target. Thus $z_{t-1}(b)\ge\min(p,z_t(a)+1)$ whenever $z_t(a)>0$.

These are the required inequalities for lowest-$y$ prefixes. Indeed the first $y$ on layer $t$ is $\max(0,t-P)$, and a forward neighbor has the same $y$ or one higher. On the growing layers the forward shadow adds one site and the backward one clips at the shorter length. In the interior of the plateau the forward shadow keeps its size and the backward one adds one up to capacity. The remaining incidences follow by applying these statements to the dual pair reflected in both axes, using \eqref{eq:slotdual}. In that application the second set may be a superset of the neighborhood, as allowed by Lemma~\ref{lem:cut}. This proves $\Gamma(C(S))\subseteq C(\Gamma(S))$.
\end{proof}

\section*{Acknowledgment}
I asked for problems posed explicitly in the literature, with particular attention to what remained after the strongest previous bounds. I also asked that a method giving a special case be tested on the full question. Astra, an AI assistant from OpenAI, identified the question of Billera and Blanco, developed the proofs, wrote and ran the integer checks, and drafted the paper.

\end{document}